\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.5cm]{geometry}
\usepackage{graphicx}
\IfFileExists{booktabs.sty}{\usepackage{booktabs}}{\newcommand{\toprule}{\hline}\newcommand{\midrule}{\hline}\newcommand{\bottomrule}{\hline}}
\usepackage[colorlinks,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\A}{\mathfrak a}

\title{Logarithmic amplification in one-dimensional inverse medium scattering}
\author{Yanbo Wang\thanks{Independent researcher. \texttt{ybwang@fudan.edu.cn}}\quad Dan Liao\thanks{Lightupsoft Pty Ltd., Adelaide 5085, Australia. \texttt{liaodan@gmail.com}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
This paper is concerned with the stability of the truncated trace formula, a layer-stripping reconstruction for the one-dimensional inverse medium problem with multifrequency impedance data measured on one side of the medium. An existing Lipschitz estimate gives a bound for uniform data errors that grows linearly with the bandwidth, whereas numerical experiments show an amplification of data errors close to one. For pairs of admissible media, we determine the worst-case amplification of a uniform data tolerance up to constant factors in all Lebesgue norms of order at least two, for large bandwidths and small tolerances. In each norm of finite order, the amplification remains bounded for tolerances above a critical scale given by a negative power of the bandwidth, grows like the iterated logarithm of the bandwidth for tolerances polynomially smaller than this scale, and becomes logarithmic only for tolerances smaller by a factor exponentially small in a power of the bandwidth. In the maximum norm, logarithmic spikes in the medium produce logarithmic amplification at the critical scale. For each fixed finite order, the leading coefficient in the divergent regime is $2/\pi$ times the supremum, over admissible media, of the norm of a Volterra solution. In $L^2$ this coefficient determines the tolerance exponent for a prescribed fraction of the full logarithmic amplification. The analysis combines the analyticity of the impedance in the upper half-plane with a one-sided polynomial construction of admissible perturbations. Numerical examples illustrate the scalar boundary term and the logarithmic spikes.
\end{abstract}



\section{Introduction}\label{sec:intro}

This paper is concerned with the stability of the truncated trace formula for the one-dimensional inverse medium problem with multifrequency data. A medium occupying the interval $[0,1]$, with squared refractive index $1+q$, is probed from the left by time-harmonic waves, and the impedance at the entrance is measured for all frequencies in a band $(0,K)$. Chen and Rokhlin \cite{CR92,Chen92} reconstructed $q$ from such data by integrating the Riccati equations of the two impedance functions together with a trace formula, which expresses $(\log(1+q))'$ as an integral of the difference of the impedances over all frequencies. Truncating this integral at $K$ gives a frequency-domain layer-stripping scheme. Its output, the observable part of the medium \cite{CR92,BT20}, defines a reconstruction map $\mathcal R_K$ from band-limited data to functions on $(0,1)$.

We measure the sensitivity of $\mathcal R_K$ by a worst-case modulus. For a tolerance $\delta>0$ and $2\le p\le\infty$, let $W_p(K,\delta)$ be the supremum of the $L^p$ distances between the outputs of $\mathcal R_K$ for two admissible media whose impedances differ by at most $\delta$ at every frequency of the band. The ratio $W_p(K,\delta)/\delta$ is the worst-case amplification, and precise definitions are given in Section~\ref{sec:prelim}. If two admissible media both fit measured data to within $\sigma$ throughout the band, their reconstructions differ by at most $W_p(K,2\sigma)$, even when the measured data do not come from an admissible medium.

Chen and Rokhlin \cite[Theorem~5.1]{CR92} proved that the observable part converges to the medium as the band edge tends to infinity, and the proof in \cite{Chen92} bounds the condition number of the scheme by the bandwidth. In a numerical experiment they nevertheless observed an amplification close to one \cite[p.~389, item~4]{CR92}. Integration by parts in the impedance phase already appears in the convergence argument of \cite[Lemma~5.4]{Chen92}. Bao and Triki \cite[Theorem~1.3]{BT20} proved a Lipschitz estimate for the observable part in the $L^1$ data norm. For a tolerance $\delta$ on $(0,K)$ it gives a bound of order $K\delta$. Wang and Liao \cite[Theorem~7.7]{WL} estimated the medium itself: for media in $H^s$, the $L^2$ distance of two media is bounded by their data distance in the norm with weight $\min(1,k^{-2})$ plus $CK^{-s}$ times their $H^s$ distance. On the class used here this gives $\|q-\tilde q\|_2\le C(\delta+K^{-s})$, since $\int_0^\infty\min(1,k^{-2})\dd k=2$.

For data on the whole frequency axis, Sylvester, Winebrenner and Gylys-Colwell \cite{SWG96} established a nonlinear Plancherel identity and the well-posedness of the forward and inverse problems. Sylvester and Winebrenner \cite[Theorem~1.4]{SW98} proved that the scattering map is a homeomorphism in a metric derived from this identity. This result also corrects the proof of continuous dependence in \cite{SWG96} (see the footnote on p.~673 of \cite{SW98}). Hitrik obtained Lipschitz estimates for the Schr\"odinger scattering transform \cite{Hit01}. His whole-axis estimate \cite[Theorem~2.4]{Hit00} controls a weighted $L^2$ norm of the primitive of the potential by the $L^2(\R)$ norm of the reflection coefficient, and \cite[Theorem~2.5]{Hit00} treats samples on the imaginary axis. Bessonov and Gubkin \cite[Theorem~1.3]{BG} obtained two-sided estimates for half-line Dirac systems in spectral metrics that use information beyond a fixed band. Bao, Zhai and Zhao \cite{BZZ} studied multi-wavenumber stability for the Schr\"odinger potential in two and three dimensions. Isaev and Novikov \cite{IN}, Karamehmedovi\'c, Car\o e and Triki \cite{KCT} and Grabovsky and Hovsepyan \cite{GH} studied problems with both an accuracy scale and a frequency scale: Fourier synthesis on a bounded set, the truncated Fourier transform, and analytic continuation in a Hardy class. For multifrequency inverse source problems, which are linear, increasing stability and the convergence of frequency-marching schemes are well understood \cite{BLT10,BLRX15,CIL16}. We refer to \cite{BLLT15,Bao22,Chen97} for the wider context of multifrequency inverse scattering.

However, little is known about how the amplification of the truncated trace formula depends jointly on the bandwidth and on the accuracy of the measurements. In particular, the gap between bounds growing with the bandwidth and the amplification close to one observed in \cite{CR92} has not been explained, and the additive estimate of \cite{WL} gives no information on changes of size $\delta$ once $\delta<K^{-s}$.

The goal of the paper is to determine the worst-case amplification $W_p(K,\delta)/\delta$ for all sufficiently large bandwidths and all sufficiently small tolerances, up to constant factors and, where possible, asymptotically. We restrict our study to one space dimension, to the specified reconstruction $\mathcal R_K$ and to the supremum over pairs of admissible media. The typical response to random noise and the optimal error over all estimators are not considered.

Let $s$ denote the smoothness index of the media. Our main results are twofold. (1) In $L^2$ the amplification is comparable to $1+\log\min\{K,1+\log^+(1/(\delta K^s))\}$, and in $L^p$ an additional term $\min\{p,\log K,\log(1/\delta)\}$ appears (Theorem~\ref{thm:small}). Thus, for each fixed finite $p$, the amplification is bounded for $\delta\ge K^{-s}$, it grows like $\log\log K$ for $\delta=K^{-A}$ with fixed $A>s$, and it is comparable to $\log K$ only when $\delta\le K^{-s}\exp(-K^\beta)$ for some fixed $\beta>0$. In $L^\infty$, by contrast, the amplification is already of order $\log K$ at $\delta=K^{-s}$, because of logarithmic spikes in the medium. (2) When the amplification diverges, its leading coefficient $\A_p$ for fixed $2\le p<\infty$ is $2/\pi$ times the supremum, over all admissible media, of the $L^p$ norm of the solution of a Volterra equation built from forward solutions (Theorem~\ref{thm:lead}). For each fixed $0<\alpha<1$, the threshold for $L^2$ amplification of at least $\alpha\A_2\log K$ at all smaller tolerances is $K^{-s}\exp(-K^{\alpha+o(1)})$ (Corollary~\ref{cor:threshold}).

Our approach is based on the structure of the trace formula: spatial integration produces a frequency weight $1/k$ and separates a scalar boundary term, which carries the logarithmic loss in $L^2$, from an oscillatory remainder. For two physical data sets the ratio of the data difference to the data sum is analytic in the upper half-plane and, since the media vanish to order $s$ at the entrance, small away from the real axis. A two-constants estimate on a half-disk then bounds the scalar term, which gives the upper bounds. For the lower bounds the scalar term is realized by perturbing the medium near the entrance. This requires control of the nonlinear remainder and an approximation of negative Fourier modes on a short arc by nonnegative powers at a controlled cost in $C^s$, a cost reminiscent of that of superoscillations \cite{TGK}. Logarithmic spikes in the medium account for the dependence on $p$.

For fixed finite $p$, logarithmic amplification requires $\delta<K^{-s}$, a scale below the bound for the truncation error of the observable part (see the discussion after Proposition~\ref{prop:obs}). In the experiment of \cite[p.~389, item~4]{CR92} the data were perturbed by truncating them after a fixed number of decimal digits, with band edges at most $28$ \cite[p.~386 and Examples~5 and~6]{CR92}. Such perturbations are not differences of physical data, and $W_p$ does not apply to them. For a general perturbation of size $\delta$, Proposition~\ref{prop:decomp} shows that in $L^p$, $p<\infty$, only the scalar boundary term $\ell$ of the linearized reconstruction can grow with $K$. This term reaches the order $\delta\log K$ for a perturbation whose phase is matched to the data (Proposition~\ref{prop:lower}), whereas for perturbations with irregular phases the contributions to $\ell$ largely cancel, as the random-phase example in Section~\ref{sec:num} shows. This phase cancellation is consistent with the amplification close to one observed in \cite{CR92}.

Several intermediate results also bound the medium itself (Corollaries~\ref{cor:bias}, \ref{cor:global} and~\ref{cor:sharp}, the second inequality of Proposition~\ref{prop:Lp}, and Proposition~\ref{prop:Linf}). For $p=2$ the bound $\|q-\tilde q\|_2\le C(\delta+K^{2-s})$ of Proposition~\ref{prop:Lp} is implied by \cite[Theorem~7.7]{WL}, whose tail $K^{-s}$ is better, whereas the $L^\infty$ bounds and the lower bounds are not contained in \cite{WL}.

The paper is organized as follows. In Section~\ref{sec:prelim}, we introduce the impedance formulation, the reconstruction map and the worst-case modulus. Section~\ref{sec:main} states the main results, Theorems~\ref{thm:small} and~\ref{thm:lead}. Section~\ref{sec:proof12} is devoted to estimates for the observable parts of pairs of media and to the proofs of both theorems. Numerical examples are presented in Section~\ref{sec:num}, and the paper is concluded with some remarks in Section~\ref{sec:disc}. Finally, Appendix~\ref{app:uniform} gives independent proofs of the uniform forward and truncation estimates.

\paragraph{Formal verification.}
All numbered statements of Sections~\ref{sec:prelim}--\ref{sec:proof12}, including Theorems~\ref{thm:small} and~\ref{thm:lead} and Corollary~\ref{cor:threshold}, have been formalized in the proof assistant Lean~4 with the library Mathlib \cite{LeanRepo}, together with the estimates of Appendix~\ref{app:uniform} that they use. The formalization starts from the Helmholtz equation and the Riccati equations \eqref{eq:riccati}, has no unproved steps and uses only the standard axioms of Lean and Mathlib. The repository contains a table that matches each statement with its Lean counterpart and lists the differences in formulation. The numerical examples are not part of the formalization.

\section{Preliminaries}\label{sec:prelim}

This section introduces the model, the class of media, the reconstruction map and the worst-case modulus, together with the uniform estimates used below. Consider
\[
\phi''(x,k)+k^2\bigl(1+q(x)\bigr)\phi(x,k)=0,\qquad x\in\R,
\]
where $q$ is real-valued and supported in $[0,1]$. Fix $n_0\in(0,1)$, an integer $s\ge5$ and $M>0$. For a reference function $q_0\in C_0^{s}([0,1])$ with $1+q_0\ge n_0$ we use the class of \cite{BT20},
\[
\Q=\Q(n_0,s,M)=\bigl\{q\in C_0^{s}([0,1]):\ \|q-q_0\|_{C^{s}}\le M,\ 1+q\ge n_0\bigr\},
\]
where $C_0^{s}([0,1])$ denotes the functions of class $C^{s}$ on $\R$ supported in $[0,1]$, so that all derivatives of order at most $s$ vanish at $x=0,1$, and $\|q\|_{C^s}=\max_{0\le j\le s}\|q^{(j)}\|_\infty$. Throughout, $s$ is the smoothness index, and the integer $m=s-1$ appears only in exponents. We write $n=\sqrt{1+q}$ and $T(x)=\int_0^xn$ for the travel time.

We use the following terminology. A medium $q$ is \emph{admissible} if $q\in\Q$, and two admissible media form an \emph{admissible pair}. The data of admissible media, defined below, are called \emph{physical data}. A medium $q\in\Q$ is \emph{strictly admissible} if $\|q-q_0\|_{C^s}<M$ and $\min(1+q)>n_0$. A medium is \emph{flat} on an interval if it vanishes there, and we call $[0,r]$ an \emph{entrance interval}. We say that $\Q$ satisfies the \emph{interior condition} if
\begin{equation}\label{eq:interior}
\text{there are } q_1\in\Q\ \text{and}\ c_0>0\ \text{such that } \|q_1-q_0\|_{C^{s}}\le M/2\ \text{and}\ 1+q_1\ge n_0+c_0 .
\end{equation}

For the class considered here, \eqref{eq:interior} holds automatically. Indeed, take $q_1=(1-\tau)q_0$ with $0<\tau<1$ so small that $\tau\|q_0\|_{C^s}\le M/2$. Then $1+q_1\ge n_0+\tau(1-n_0)$. We make this condition explicit to indicate where the lower bounds use it.

Let $\phi_\pm$ be the solutions with incident waves $e^{\pm ikx}$ and outgoing scattered waves. The impedance functions \cite{CR92} are
\[
p_\pm(x,k)=\pm\frac{\phi_\pm'(x,k)}{ik\,\phi_\pm(x,k)} .
\]
They satisfy the Riccati equations
\begin{equation}\label{eq:riccati}
p_\pm'\pm ik\,p_\pm^2=\pm ik(1+q),\qquad p_+(x,k)=1\ (x\ge1),\quad p_-(x,k)=1\ (x\le0).
\end{equation}
Equivalently, $p_+=v/u$, where $u'=ikv$, $v'=ik(1+q)u$ on $[0,1]$ and $u(1)=v(1)=1$, and $p_-$ is obtained in the same way from the left. This first-order system makes sense for every $q\in C[0,1]$ with $1+q>0$ and gives the continuous extensions $p_\pm(x,0)=1$ (Appendix~\ref{app:uniform}). The data of $q$ are the entrance impedances $d_q(k)=p_+(0,k)=\frac{1-R(k)}{1+R(k)}$, where $R$ is the reflection coefficient.

\begin{remark}\label{rem:sign}
To fix signs, differentiation of $\phi_+^\prime/(ik\phi_+)$ gives $p_+^\prime=ik(1+q-p_+^2)$, in agreement with \cite[(117)--(118)]{CR92}. We use this convention throughout, including in the difference equations corresponding to \cite[(43)--(44)]{BT20}.
\end{remark}

For real $k$ we have the symmetry $p_\pm(x,-k)=\overline{p_\pm(x,k)}$ \cite[Observation~3.1]{CR92}, hence $d_q(-k)=\overline{d_q(k)}$. We use the following estimates of Chen and Rokhlin. Independent proofs with constants uniform over $\Q$, based on the flux identity on bounded half-disks and a finite Riccati expansion at large frequencies, are given in Appendix~\ref{app:uniform}. Constants $C,c,C_\Q$ may depend on the class and change between occurrences.

\begin{proposition}[{\cite[Theorems~4.1--4.3]{CR92}, \cite[Chapter~4]{Chen92}}]\label{prop:chen}
There are constants $b,B,c_1,c_2,c_3>0$ depending only on $\Q$ such that for all $q\in\Q$, $x\in[0,1]$ and $k\in\R$:
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
\item $|p_\pm(x,k)|\le B$ and $\Rea p_\pm(x,k)\ge b$;
\item $\bigl|\exp\bigl(2ik\int_t^xp_\pm(\tau,k)\dd\tau\bigr)\bigr|\le c_1$ for all $t,x\in[0,1]$, and $|p_\pm'(x,k)|\le c_2$;
\item for $|k|\ge1$, $p_\pm(x,k)=n(x)\pm\dfrac{i\,q'(x)}{4(1+q(x))\,k}+e_\pm(x,k)$ with $|e_\pm|\le c_3|k|^{-2}$;
\item for $|k|\ge1$, $|\overline{p_+(x,k)}-p_-(x,k)|\le c_3|k|^{1-s}$.
\end{enumerate}
\end{proposition}

The trace formula of \cite[Theorem~4.4]{CR92} reads $\bigl(\log(1+q)\bigr)'=\frac2\pi\operatorname{p.v.}\!\int_{\R}(p_+-p_-)\dd k$, the limit being taken over symmetric intervals. Truncating at a band edge $K>0$ leads to the following definition.

\begin{definition}[observable part {\cite{CR92,BT20}}]\label{def:obs}
For continuous data $d$ on $[-K,K]$ with $d(-k)=\overline{d(k)}$, whenever the system below has a solution on $[0,1]$, the observable part $q_K=\mathcal R_K(d)$ is the component $q_K$ of the solution $(p_{K,+},p_{K,-},q_K)$ of
\begin{align*}
&p_{K,\pm}'\pm ik\,p_{K,\pm}^2=\pm ik(1+q_K),\qquad (\log(1+q_K))'=\frac2\pi\int_{-K}^{K}(p_{K,+}-p_{K,-})\dd k,\\
&p_{K,+}(0,k)=d(k),\quad p_{K,-}(0,k)=1,\quad q_K(0)=0,\qquad x\in(0,1),\ |k|\le K.
\end{align*}
We call $p_{K,\pm}$ the truncated impedances and $\mathcal R_K$ the reconstruction map.
\end{definition}

The next result, a uniform version of the convergence theorem of Chen and Rokhlin, shows that $\mathcal R_K$ is defined on physical data for large $K$.

\begin{proposition}[{\cite[Theorem~5.1]{CR92}, \cite[Theorem~5.1 and its proof]{Chen92}}]\label{prop:obs}
There are $k_\Q,c_4>0$ such that for $q\in\Q$ and $K\ge k_\Q$, the system of Definition~\ref{def:obs} with $d=d_q$ has a unique solution, and
\[
\sup_{x\in[0,1],\,|k|\le K}|p_{K,\pm}(x,k)-p_\pm(x,k)|+\|q_K-q\|_{L^\infty(0,1)}\le c_4\,K^{2-s}.
\]
\end{proposition}

Bao and Triki \cite[Lemma~3.2]{BT20} state an $O(K^{1-s})$ estimate for both quantities. Appendix~\ref{app:uniform} obtains $O(K^{1-s})$ for the medium, but only $O(K^{2-s})$ for the impedances, and we use only the common rate $K^{2-s}$.

By Proposition~\ref{prop:obs}, for $K\ge k_\Q$, with $k_\Q$ increased if necessary, the truncated impedances satisfy the bounds of Proposition~\ref{prop:chen}(a)--(c) on $[0,1]\times[-K,K]$, after replacing $b$ by a smaller constant and $B,c_1,c_2,c_3$ by larger constants depending only on $\Q$, still denoted by the same symbols. Indeed, the impedances change by at most $c_4K^{2-s}$, so the exponent in (b) changes by at most $2|k|c_4K^{2-s}\le2c_4K^{3-s}$. For the derivatives, $p_{K,+}'-p_+'=ik[(q_K-q)-(p_{K,+}^2-p_+^2)]=O(K^{3-s})$, and since $s\ge4$ the additional error $c_4K^{2-s}$ in (c) is at most $c_4k^{-2}$ for $|k|\le K$. Part (d) is used only for the exact impedances, which we denote by $p^{\rm e}_\pm$ when they must be distinguished from the truncated ones, and the truncation error is then estimated separately. Below we use the bounds (a)--(c) for the truncated impedances without further comment, and we allow $k_\Q$ to be enlarged finitely many times without notice.

For $K\ge k_\Q$, a tolerance $\delta>0$ and $2\le p\le\infty$ we define the worst-case modulus
\[
 W_p(K,\delta)=\sup\Bigl\{\|\mathcal R_K(d_q)-\mathcal R_K(d_{\tilde q})\|_{L^p(0,1)}:\ q,\tilde q\in\Q,\ \|d_q-d_{\tilde q}\|_{L^\infty(0,K)}\le\delta\Bigr\},
\]
in which $q=\tilde q$ is allowed. The amplification is described by the quantities
\[
 L=1+\log^+\!\frac{1}{\delta K^s},\qquad
 D=1+\log\min\{K,L\},\qquad
 H=\min\{\log K,\log(1/\delta)\}\quad(\delta<1),
\]
where $\log^+u=\max(0,\log u)$. Thus $L-1$ is the number of $e$-folds by which $\delta$ lies below $K^{-s}$, and $L=D=1$ for $\delta\ge K^{-s}$.

\section{Statement of the main results}\label{sec:main}

Throughout this section, $\Q=\Q(n_0,s,M)$ is as in Section~\ref{sec:prelim}. Our first main result, proved in Section~\ref{sec:small}, is a two-sided estimate for the worst-case modulus at all error scales.

\begin{theorem}\label{thm:small}
Assume that $\Q$ satisfies the interior condition \eqref{eq:interior}. There exist $K_*,\delta_*,c,C>0$ such that for $K\ge K_*$, $0<\delta\le\delta_*$ and $2\le p\le\infty$,
\begin{equation}\label{eq:allscales}
 c\delta\big(D+\min\{p,H\}\big)\le W_p(K,\delta)
 \le C\delta\big(D+\min\{p,H\}\big).
\end{equation}
The constants are independent of $K,\delta,p$. The upper bound holds without the interior condition.
\end{theorem}

\begin{remark}\label{rem:small}
The estimate \eqref{eq:allscales} consists of two parts. The term $D$ describes the amplification in the mean. It equals one for $\delta\ge K^{-s}$, increases as $\delta$ decreases below $K^{-s}$, and never exceeds $1+\log K$. The term $\min\{p,H\}$ comes from logarithmic spikes in the medium and describes the additional loss in $L^p$ as $p$ increases, and it saturates at $H$. In particular $W_2/\delta\asymp D$. This gives a criterion for logarithmic amplification along any tolerance schedule $\delta=\delta(K)$ in the range of Theorem~\ref{thm:small}:
\[
 W_2/\delta\asymp\log K
 \quad\Longleftrightarrow\quad
 \delta(K)\le K^{-s}\exp(-K^\beta)
 \quad\text{eventually for some fixed }\beta>0.
\]
Indeed, $D\ge c'\log K$ forces $L-1\ge K^{c'/2}$ for all sufficiently large $K$, and the converse follows directly. The constants in the comparison can depend on the schedule.
\end{remark}

To state the leading coefficient we need the response of the reconstruction to a constant boundary term. For $q\in\Q$ with impedances $p_\pm$ define the kernels
\begin{equation}\label{eq:Bq}
 \mathcal K_q(u,t)=\lim_{k_*\to\infty}\int_{-k_*}^{k_*}k\Bigl(e^{-2ik\int_t^up_+(\tau,k)\dd\tau}+e^{2ik\int_t^up_-(\tau,k)\dd\tau}\Bigr)\dd k,\qquad
 B_q(x,t)=\frac{2i}{\pi}\int_t^x\mathcal K_q(u,t)\dd u
\end{equation}
for $0\le t\le u\le x\le1$. By Lemma~\ref{lem:kernels}(i) below the limit exists uniformly, and $B_q$ is real and bounded uniformly in $q\in\Q$. By Lemma~\ref{lem:volterra} below we may therefore define $U_q$ as the unique bounded solution of the Volterra equation
\begin{equation}\label{eq:coefficient}
 \frac{U_q(x)}{1+q(x)}=1+\int_0^x B_q(x,t)U_q(t)\dd t ,
\end{equation}
and put
\[
 \A_p=\frac2\pi\sup_{q\in\Q}\|U_q\|_p\quad(2\le p<\infty).
\]
If two reconstructions differ by a data term whose scalar boundary part is $\ell$ (defined in \eqref{eq:ell} below), their difference is $\ell U_q$ up to lower-order terms by Lemma~\ref{lem:scalar}, so $U_q$ is the response of the reconstruction to a unit scalar boundary term. At $q=0$ the kernel vanishes and $U_0=1$, so $\A_p\ge2/\pi$ whenever $0\in\Q$. The next theorem, proved in Section~\ref{sec:leading}, identifies $\A_p$ as the leading coefficient when the amplification diverges.

\begin{theorem}\label{thm:lead}
Assume that $\Q$ satisfies the interior condition. For each fixed $2\le p<\infty$, $0<\A_p<\infty$ and
\[
 \frac{W_p(K,\delta)}{\delta D}\longrightarrow\A_p
 \qquad\text{whenever } K\to\infty,\quad D\to\infty .
\]
\end{theorem}

\begin{remark}
Theorem~\ref{thm:lead} is consistent with Theorem~\ref{thm:small}: for finite $p$ and $D\to\infty$ the term $\min\{p,H\}$ is of lower order, and the constant in front of $D$ becomes $\A_p$. The limit is joint: it holds along every sequence $(K_j,\delta_j)$ with $K_j\to\infty$ and $D(K_j,\delta_j)\to\infty$.
\end{remark}

We now determine the tolerance exponent for a prescribed fraction of the leading logarithmic amplification in $L^2$.

\begin{corollary}\label{cor:threshold}
Assume that $\Q$ satisfies the interior condition \eqref{eq:interior}. Let $K_*,\delta_*$ be as in Theorem~\ref{thm:small} and fix $0<\eta<\A_2$. For $K\ge K_*$ define
\[
 T_\eta(K)=\sup\Bigl(\{0\}\cup\bigl\{0<r\le\delta_*:\ W_2(K,\delta)\ge\eta\delta\log K\ \text{ for all }0<\delta\le r\bigr\}\Bigr).
\]
Then $0<T_\eta(K)<K^{-s}$ for all sufficiently large $K$, and
\[
 \lim_{K\to\infty}\frac{\log\log\bigl(1/(K^sT_\eta(K))\bigr)}{\log K}=\frac{\eta}{\A_2}.
\]
\end{corollary}

\begin{proof}
Choose $0<\beta_-<\eta/\A_2<\beta_+<1$ and set $r_\pm(K)=K^{-s}\exp(-K^{\beta_\pm})$, so that $D(K,r_\pm(K))=1+\beta_\pm\log K+o(1)$. By Theorem~\ref{thm:lead}, $W_2(K,r_-(K))/(r_-(K)\log K)\to\A_2\beta_-<\eta$, so the defining inequality fails at $\delta=r_-(K)$ and $T_\eta(K)\le r_-(K)$ for all sufficiently large $K$.

We claim that the defining inequality holds for every $0<\delta\le r_+(K)$ once $K$ is sufficiently large. Otherwise it fails along a sequence $K_j\to\infty$, $0<\delta_j\le r_+(K_j)$. Since $D$ is nonincreasing in $\delta$, $D(K_j,\delta_j)\ge D(K_j,r_+(K_j))\to\infty$, and the joint limit in Theorem~\ref{thm:lead} gives
\[
 \liminf_{j\to\infty}\frac{W_2(K_j,\delta_j)}{\delta_j\log K_j}\ge\A_2\beta_+>\eta ,
\]
a contradiction. Hence $r_+(K)\le T_\eta(K)\le r_-(K)$ for all sufficiently large $K$, which gives
\[
 \beta_-\le\frac{\log\log\bigl(1/(K^sT_\eta(K))\bigr)}{\log K}\le\beta_+ .
\]
Letting $\beta_\pm$ tend to $\eta/\A_2$ completes the proof.
\end{proof}

We note that the corollary determines $\log(1/(K^sT_\eta(K)))$ only as $K^{\eta/\A_2+o(1)}$, and it does not cover the critical level $\eta=\A_2$.

\section{Proof of Theorems~\ref{thm:small} and~\ref{thm:lead}}\label{sec:proof12}

Sections~\ref{sec:upper} and~\ref{sec:lin} estimate the effect of a data perturbation at each frequency on the observable parts. We then determine which perturbations can be realized by admissible pairs: analyticity limits them from above in Section~\ref{sec:Lp}, while logarithmic spikes in Section~\ref{sec:sharp} and a one-sided construction in Section~\ref{sec:small} realize them from below. The proofs of Theorems~\ref{thm:small} and~\ref{thm:lead} are completed in Sections~\ref{sec:small} and~\ref{sec:leading}.

We specify data perturbations for $k>0$ and extend them by conjugate symmetry. For example, $i\delta$ on the positive axis extends to $i\delta\sgn(k)$. For a data perturbation $\eps$ on $(-K,K)$ with $\eps(-k)=\overline{\eps(k)}$, let
\[
N_K(\eps)=\int_0^{K}|\eps(k)|\min\Bigl(1,\frac1k\Bigr)\dd k .
\]
For $K\ge1$ we have $N_K(\eps)\le\|\eps\|_{L^\infty(0,K)}(1+\log K)$, whereas $\|\eps\|_{L^1(0,K)}$ can be as large as $K\|\eps\|_{L^\infty}$.

\subsection{A weighted bound for the observable part}\label{sec:upper}
The following estimate, proved at the end of this subsection, improves the $L^1$ bound of \cite[Theorem~1.3]{BT20}.

\begin{proposition}\label{prop:stab}
There is $\Lambda_\Q>0$ such that for $q,\tilde q\in\Q$ with data $d_q,d_{\tilde q}$, $\eps=d_q-d_{\tilde q}$ and $K\ge k_\Q$,
\[
\|q_K-\tilde q_K\|_{L^\infty(0,1)}\le\Lambda_\Q\,N_K(\eps).
\]
\end{proposition}

Combined with Proposition~\ref{prop:obs}, this gives the following two estimates for the media.

\begin{corollary}\label{cor:bias}
For $q,\tilde q\in\Q$ and $K\ge k_\Q$, $\ \|q-\tilde q\|_{L^\infty(0,1)}\le\Lambda_\Q N_K(d_q-d_{\tilde q})+2c_4K^{2-s}.$
\end{corollary}

\begin{corollary}\label{cor:global}
There are $C,\bar\eps>0$ such that for $q,\tilde q\in\Q$ with $\eps_0:=\|d_q-d_{\tilde q}\|_{L^\infty(0,\infty)}\le\bar\eps$,
\[
\|q-\tilde q\|_{L^\infty(0,1)}\le C\,\eps_0\Bigl(1+\log\frac1{\eps_0}\Bigr).
\]
\end{corollary}
\begin{proof}
At $\eps_0=0$ take the limit in Corollary~\ref{cor:bias} as $K\to\infty$ and interpret the modulus by continuity. Otherwise take $K=\eps_0^{-1/(m-1)}$, which is $\ge k_\Q$ if $\bar\eps$ is small, and use $N_K(\eps)\le\eps_0(1+\frac1{s-2}\log\frac1{\eps_0})$ in Corollary~\ref{cor:bias}.
\end{proof}

We follow the approach of \cite[Section~3]{BT20} but keep the oscillation of the data term in the spatial variable, which yields the weight in $N_K$ (compare \cite[(47)--(48)]{BT20}). The log ratio is written as a data term plus a Volterra integral in Lemma~\ref{lem:rep}, the data term is bounded by a constant times $N_K(\eps)$ in Lemma~\ref{lem:osc}, and the kernel is bounded uniformly in Lemma~\ref{lem:kernel}. Let $p_\pm,\tilde p_\pm$ be the truncated impedances of $q,\tilde q$, with the subscript $K$ dropped, $\hat q=q_K-\tilde q_K$, $\zeta_\pm=p_\pm-\tilde p_\pm$, and
\[
P=p_++\tilde p_+,\qquad A_+(t,u;k)=ik\int_t^uP(\tau,k)\dd\tau,\qquad A_-(t,u;k)=ik\int_t^u(p_-+\tilde p_-)(\tau,k)\dd\tau .
\]

\begin{lemma}[representation formula]\label{lem:rep}
Let $q,\tilde q\in\Q$ and $K\ge k_\Q$. For $x\in[0,1]$,
\begin{equation}\label{eq:rep}
\log\frac{1+q_K(x)}{1+\tilde q_K(x)}=E(x)+\frac{2i}{\pi}\int_0^x\!\!\int_0^u\hat q(t)\,\mathcal K(u,t)\dd t\dd u,
\end{equation}
where
\[
E(x)=\frac2\pi\int_{-K}^{K}\eps(k)\Bigl[\int_0^xe^{-A_+(0,u;k)}\dd u\Bigr]\dd k,\qquad \mathcal K(u,t)=\int_{-K}^{K}k\bigl(e^{-A_+(t,u;k)}+e^{A_-(t,u;k)}\bigr)\dd k .
\]
\end{lemma}
\begin{proof}
Subtracting the two Riccati systems and using $p^2-\tilde p^2=(p+\tilde p)(p-\tilde p)$, we obtain the \emph{exact} linear equations
\[
\zeta_+'+ikP\zeta_+=ik\hat q,\quad \zeta_+(0)=\eps;\qquad \zeta_-'-ik(p_-+\tilde p_-)\zeta_-=-ik\hat q,\quad \zeta_-(0)=0,
\]
so that $\zeta_+(u)=\eps e^{-A_+(0,u)}+ik\int_0^u\hat q(t)e^{-A_+(t,u)}\dd t$ and $\zeta_-(u)=-ik\int_0^u\hat q(t)e^{A_-(t,u)}\dd t$. Integrating the difference of the two truncated trace formulas over $(0,x)$ and using $q_K(0)=\tilde q_K(0)=0$ gives $\log\frac{1+q_K}{1+\tilde q_K}(x)=\frac2\pi\int_0^x\int_{-K}^{K}(\zeta_+-\zeta_-)\dd k\dd u$, which is \eqref{eq:rep}.
\end{proof}

\begin{lemma}[oscillatory integral]\label{lem:osc}
There is $C_\Q$ such that for $q,\tilde q\in\Q$, $K\ge k_\Q$, $x\in[0,1]$ and $|k|\le K$,
\[
\Bigl|\int_0^xe^{-A_+(0,u;k)}\dd u\Bigr|\le C_\Q\min\Bigl(1,\frac1{|k|}\Bigr).
\]
\end{lemma}
\begin{proof}
Proposition~\ref{prop:chen}(b) and the identity $|e^{a+b}|=|e^{2a}|^{1/2}|e^{2b}|^{1/2}$ give $|e^{-A_+(0,u)}|\le c_1$, hence the bound $c_1$. For $|k|\ge1$, since $\partial_ue^{-A_+(0,u)}=-ikP(u)e^{-A_+(0,u)}$ and $|P|\ge\Rea P\ge 2b$, integration by parts gives
\[
\int_0^xe^{-A_+(0,u)}\dd u=-\Bigl[\frac{e^{-A_+(0,u)}}{ikP(u)}\Bigr]_0^x-\int_0^xe^{-A_+(0,u)}\frac{P'(u)}{ikP(u)^2}\dd u ,
\]
and both terms are at most $C/|k|$ by Proposition~\ref{prop:chen}(a), (b).
\end{proof}

The proof rests on the bound $|P'|\le C$, uniform in $k$, which reflects a cancellation in the WKB expansion.

\begin{lemma}[boundedness of the kernel]\label{lem:kernel}
For $u,t\in[0,1]$ and $K\ge k_\Q$, $|\mathcal K(u,t)|\le C_\Q$.
\end{lemma}
\begin{proof}
We give the details of the frequency cancellation underlying \cite[Lemma~3.3]{BT20}. The data and the truncated system are conjugate symmetric under $k\mapsto-k$, so the truncated impedances satisfy $p_\pm(x,-k)=\overline{p_\pm(x,k)}$, hence $A_\pm(t,u;-k)=\overline{A_\pm(t,u;k)}$ and
\[
\mathcal K(u,t)=2i\int_0^{K}k\,\Ima f(k)\dd k,\qquad f=e^{-A_+(t,u;k)}+e^{A_-(t,u;k)} .
\]
By Proposition~\ref{prop:chen}(b), $|e^{\pm ik\int_t^sp}|\le c_1^{1/2}$, so $|e^{-A_+}|,|e^{A_-}|\le c_1$ and, for $0<k<1$, $|k\Ima f|\le2c_1$. Now let $1\le k\le K$. For real $k$, $\overline{e^{-A_+(t,u)}}=\exp\bigl(ik\int_t^u\overline{(p_++\tilde p_+)}\bigr)$, hence
\[
e^{A_-}=\overline{e^{-A_+}}\,e^{z},\qquad z=ik\int_t^u\bigl[(p_--\overline{p_+})+(\tilde p_--\overline{\tilde p_+})\bigr]\dd\tau .
\]
By Proposition~\ref{prop:obs}, the truncated impedances differ from the exact impedances $p^{\rm e}_\pm$ by at most $c_4K^{2-s}$, and applying Proposition~\ref{prop:chen}(d) to $p^{\rm e}_\pm$ we get $|z|\le2k(c_3k^{1-s}+2c_4K^{2-s})\le C(k^{2-s}+k\,K^{2-s})\le C'$. Since $\overline{e^{-A_+}}+e^{-A_+}$ is real, $\Ima f=\Ima\bigl(\overline{e^{-A_+}}(e^z-1)\bigr)$, so $|\Ima f|\le c_1|z|e^{|z|}\le C(k^{2-s}+k\,K^{2-s})$. Therefore
\[
|\mathcal K(u,t)|\le4c_1+C\int_1^{K}\bigl(k^{3-s}+k^2K^{2-s}\bigr)\dd k\le C\Bigl(1+\frac1{s-4}+K^{5-s}\Bigr)\le C_\Q ,
\]
where we used $s\ge5$. The same computation appears in \cite[(5.66)--(5.69)]{Chen92}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:stab}]
Lemma~\ref{lem:osc} and the symmetry of $\eps$ give $|E(x)|\le\frac{4C_\Q}{\pi}N_K(\eps)$, and by Lemma~\ref{lem:kernel} the second term in \eqref{eq:rep} is at most $\frac{2C_\Q}{\pi}\int_0^x|\hat q|$. By Proposition~\ref{prop:obs}, for $K\ge k_\Q$ both $1+q_K$ and $1+\tilde q_K$ take values in $[n_0/2,\,2\sup_{q\in\Q}\|1+q\|_\infty]$, so $|\hat q|\le C|\log\frac{1+q_K}{1+\tilde q_K}|$. Hence $|\hat q(x)|\le C(N_K(\eps)+\int_0^x|\hat q|)$, and Gronwall's inequality gives the claim.
\end{proof}

\subsection{The boundary term and the linearized inverse}\label{sec:lin}
The logarithmic loss in $L^2$ comes from a single boundary term. To isolate it, we first study the linearized reconstruction, obtained by formally linearizing the system of Definition~\ref{def:obs} at $d_q$. Only the linear operator $\mathcal L_K$ defined below is used, and no differentiability of $\mathcal R_K$ is needed. Fix $q\in\Q$ with data $d_q$. For a perturbation $\eps\in L^\infty(-K,K)$ with $\eps(-k)=\overline{\eps(k)}$, let $(v_+,v_-,\dot q)$ solve the linearized truncated system
\begin{equation}\label{eq:lin}
\begin{aligned}
&v_+'+2ikp_+v_+=ik\dot q,\quad v_+(0)=\eps;\qquad v_-'-2ikp_-v_-=-ik\dot q,\quad v_-(0)=0;\\
&\Bigl(\frac{\dot q}{1+q_K}\Bigr)'=\frac2\pi\int_{-K}^{K}(v_+-v_-)\dd k,\quad \dot q(0)=0,
\end{aligned}
\end{equation}
where $p_\pm$ are the truncated impedances of $q$. This linear Volterra system has a unique solution, and we write $\dot q=:\mathcal L_K\eps$. With $P=2p_+$ and with $p_-+\tilde p_-$ replaced by $2p_-$ in $A_-$, the functions $E$ and $\mathcal K$ are given by the same formulas and Lemma~\ref{lem:kernel} holds with the same proof. Exactly as in Lemma~\ref{lem:rep} we obtain
\begin{equation}\label{eq:replin}
\frac{\dot q(x)}{1+q_K(x)}=E(x)+\frac{2i}{\pi}\int_0^x\!\!\int_0^u\dot q(t)\mathcal K(u,t)\dd t\dd u,
\end{equation}
and the proof of Proposition~\ref{prop:stab} gives $\|\mathcal L_K\eps\|_{L^\infty}\le\Lambda_\Q N_K(\eps)$ after enlarging $\Lambda_\Q$.

\begin{proposition}[structure of the data term]\label{prop:decomp}
Let $K\ge k_\Q$. In the linearized case let $q\in\Q$, $P=2p_+$, and let $E$ be the data term in \eqref{eq:replin}. In the case of two media $q,\tilde q\in\Q$ let $P=p_++\tilde p_+$, and let $E$ be the data term in Lemma~\ref{lem:rep}. Here $p_+,\tilde p_+$ are truncated impedances. Let
\begin{equation}\label{eq:ell}
\ell(\eps)=\frac2\pi\int_{1\le|k|\le K}\frac{\eps(k)}{ik\,P(0,k)}\dd k ,
\end{equation}
a real number independent of $x$. Then for $2\le p<\infty$, with $1/p+1/p'=1$ and $C_\Q$ independent of $p$ and $K$,
\[
\|E-\ell(\eps)\|_{L^p(0,1)}\le C_\Q\Bigl(\|\eps\|_{L^1(-1,1)}+\Bigl\|\frac{\eps}{k}\Bigr\|_{L^{p'}(1\le|k|\le K)}\Bigr) .
\]
In particular, if $|\eps|\le\delta$, then $\|E-\ell(\eps)\|_{L^p(0,1)}\le 2C_\Q\,p\,\delta$.
\end{proposition}
\begin{proof}
Split $E=E_{\rm low}+E_{\rm high}$ according to $|k|<1$ and $1\le|k|\le K$. By Lemma~\ref{lem:osc}, $|E_{\rm low}(x)|\le C\|\eps\|_{L^1(-1,1)}$. For $E_{\rm high}$ we use the integration by parts of Lemma~\ref{lem:osc}. With $g=\mathbf 1_{\{1\le |k|\le K\}}\eps/(ik)$ extended by zero off this set,
\[
E_{\rm high}(x)-\ell(\eps)=-\frac2\pi\int_{1\le|k|\le K}g(k)\Bigl[\frac{e^{-A_+(0,x;k)}}{P(x,k)}+\int_0^xe^{-A_+(0,u;k)}\frac{P'(u,k)}{P(u,k)^2}\dd u\Bigr]\dd k .
\]
One more integration by parts shows that the second term in the brackets is $O(1/|k|)$, provided $|P''|\le C$. This bound comes from differentiating the Riccati equation, separately for $q$ and $\tilde q$. For the exact impedance $p^{\rm e}_+$ we have $(p^{\rm e}_+)''=ikq'+2k^2p^{\rm e}_+\bigl((1+q)-(p^{\rm e}_+)^2\bigr)$, and after inserting Proposition~\ref{prop:chen}(c) the two terms of order $k$ cancel, so $|(p^{\rm e}_+)''|\le C$. The truncated impedance satisfies the same equation with $q_K$ in place of $q$, so $p_+''-(p^{\rm e}_+)''=O(k^2K^{2-s})+O(|k|\,|(q_K-q)'|)$. The difference of the two trace formulas, Proposition~\ref{prop:obs} and Proposition~\ref{prop:chen}(d) give $|(q_K-q)'|\le CK^{3-s}$, because by symmetry only $\Rea(p^{\rm e}_+-p^{\rm e}_-)=O(k^{1-s})$ remains in the tail integral. For $s\ge4$ this error is therefore bounded for $|k|\le K$, and the contribution of this part is pointwise at most $C\int_{1\le|k|\le K}|g|/|k|\le C\|g\|_{L^{p'}}\|1/k\|_{L^p(|k|\ge1)}\le2C\|g\|_{L^{p'}}$, by H\"older's inequality and $\|1/k\|_{L^p(|k|\ge1)}=(2/(p-1))^{1/p}\le2$.

For the first term, let $\tilde T(x)=\int_0^x\tilde n$ and $\sigma=T+\tilde T$, with $\tilde q=q$ and $\sigma=2T$ in the linearized case. By Proposition~\ref{prop:chen}(c), $ik\int_0^xp_+=ikT(x)-\frac14\log(1+q(x))+O(1/k)$, similarly for $\tilde p_+$, and $P=n+\tilde n+O(1/k)$. Hence
\[
\frac{e^{-A_+(0,x;k)}}{P(x,k)}=\alpha(x)\,e^{-ik\sigma(x)}+r(x,k),\qquad \alpha=\frac{(n\tilde n)^{1/2}}{n+\tilde n}\le\frac12,\qquad|r(x,k)|\le\frac{C}{|k|} .
\]
The contribution of the remainder is pointwise at most $2C\|g\|_{L^{p'}}$ in the same way. The main part is $-\frac2\pi \alpha(x)\hat g(\sigma(x))$ with $\hat g(\sigma)=\int g(k)e^{-ik\sigma}\dd k$. Since $\dd x=\dd\sigma/(n+\tilde n)\le\dd\sigma/(2\sqrt{n_0})$, the Hausdorff--Young inequality $\|\hat g\|_{L^p(\R)}\le(2\pi)^{1/p}\|g\|_{L^{p'}}$ bounds its $L^p(0,1)$ norm by \[\frac1\pi(2\pi)^{1/p}(2\sqrt{n_0})^{-1/p}\|g\|_{L^{p'}}\le\max(1,(2\sqrt{n_0})^{-1/2})\|g\|_{L^{p'}},\] uniformly in $p$. Finally, if $|\eps|\le\delta$, then $\|\eps\|_{L^1(-1,1)}\le2\delta$ and $\|g\|_{L^{p'}}^{p'}\le2\delta^{p'}\int_1^\infty k^{-p'}\dd k=2(p-1)\delta^{p'}$, so $\|g\|_{L^{p'}}\le2(p-1)\delta$.
\end{proof}

The $L^p$ bounds for $E$ transfer to the medium. By Lemmas~\ref{lem:rep}, \ref{lem:kernel} and the comparison in the proof of Proposition~\ref{prop:stab}, $\hat q=q_K-\tilde q_K$ satisfies $|\hat q(x)|\le C|E(x)|+C\int_0^x|\hat q|$. With $Y(x)=\int_0^x|\hat q|$ we have $Y'\le C|E|+CY$, so $Y\le Ce^C\|E\|_{L^1}\le Ce^C\|E\|_{L^p}$, and hence, with $C$ independent of $p$,
\begin{equation}\label{eq:EL2}
\|\hat q\|_{L^p(0,1)}\le C\|E\|_{L^p(0,1)},\qquad 1\le p\le\infty .
\end{equation}
In the linearized case, \eqref{eq:replin} likewise gives $\|\dot q\|_{L^p}\le C\|E\|_{L^p}$.

For the constant $\ell(\eps)$, in general only $|\ell(\eps)|\le CN_K(\eps)\le C\delta(1+\log K)$ holds, and the following perturbation shows that this bound is attained.

\begin{proposition}[lower bound for the linearized reconstruction]\label{prop:lower}
Let $q\in\Q$, $K\ge k_\Q$ and $\delta>0$, and let $\eps_\star(k)=i\delta\,\sgn(k)\,P(0,k)/|P(0,k)|$. Since $P(0,k)=2p_{K,+}(0,k)=2d_q(k)$, the perturbation $\eps_\star=i\delta\sgn(k)\,d_q/|d_q|$ depends only on the data. Then $|\eps_\star|=\delta$ for $k\ne0$, $\eps_\star(-k)=\overline{\eps_\star(k)}$, and
\[
\|\mathcal L_K\eps_\star\|_{L^2(0,1)}\ge c_\Q\,\delta\log K-C_\Q\,\delta ,
\]
with $c_\Q>0$. In particular, as $K\to\infty$, $\sup_{|\eps|\le\delta}\|\mathcal L_K\eps\|_{L^r(0,1)}\asymp\delta\log K$ for both $r=2$ and $r=\infty$.
\end{proposition}
\begin{proof}
The upper bound in the last statement follows from $\|\mathcal L_K\eps\|_{L^\infty}\le\Lambda_\Q N_K(\eps)$ and $N_K(\eps)\le\delta(1+\log K)$, so it remains to prove the lower bound. For $|k|\ge1$, positive or negative, one checks that $\eps_\star(k)/(ikP(0,k))=\delta/(|k|\,|P(0,k)|)>0$, and $|P(0,k)|\le2B$ by the bounds for the truncated impedances. Therefore
\[
\ell(\eps_\star)=\frac4\pi\int_1^{K}\frac{\delta\dd k}{k\,|P(0,k)|}\ge\frac{2\delta}{\pi B}\log K .
\]
Proposition~\ref{prop:decomp} with $p=2$ gives $\|E-\ell(\eps_\star)\|_{L^2}\le C\delta$. Let $\dot q=\mathcal L_K\eps_\star$. By the upper bound, $\|\dot q\|_\infty\le\Lambda_\Q\delta(1+\log K)$, so the second term in \eqref{eq:replin} is at most $C'x\,\delta(1+\log K)$. Choosing $x_0\in(0,1]$ with $C'x_0\le\frac{1}{\pi B}$, we have on $(0,x_0)$
\[
\Bigl|\frac{\dot q}{1+q_K}\Bigr|\ge\frac{\delta}{\pi B}(\log K-1)-|E-\ell(\eps_\star)|,
\]
and taking the $L^2(0,x_0)$ norm and using $1+q_K\ge n_0/2$ gives the claim.
\end{proof}

\begin{remark}[the obstruction]\label{rem:obstruction}
For large $k$, $P(0,k)\approx2$ and $\eps_\star\approx i\delta\sgn(k)$. This leading term is odd and purely imaginary. Oscillatory perturbations such as $\delta e^{2ikT_*}$ and $i\delta e^{2ikT_*}$, where $T_*=T(x_*)$ is the travel time to a point $x_*\in(0,1)$, have $|\ell(\eps)|\le C_{T_*}\delta$ by integration by parts in $k$ after replacing $1/P(0,k)$ by $1/2+O(k^{1-s})$. By Proposition~\ref{prop:decomp} and \eqref{eq:EL2}, their response is bounded by $C_{T_*}p\delta$ in $L^p$, uniformly in $K$. In $L^\infty$ the phase-matched perturbation with the factor $i$ still produces a logarithmically growing spike at $T(x)=T_*$ for the linearized output. At $x_*$ the leading Fourier term in $E-\ell$ is $-(2/\pi)\delta\log K$, with error $O(\delta)$, while the integral term in \eqref{eq:replin} is $O(\|\dot q\|_1)=O(\delta)$ by the $p=2$ estimate. Since $\ell(\eps)$ is bounded here, the dependence on $p$ in Proposition~\ref{prop:decomp} cannot be removed as $p\to\infty$.
\end{remark}

\subsection{Analyticity of the data and an \texorpdfstring{$L^p$}{Lp} bound}\label{sec:Lp}
For physical data, Proposition~\ref{prop:decomp} reduces the problem to estimating the scalar $\ell(\eps)$. Analyticity bounds $|\ell|$ by a constant times the sum of the band discrepancy and a tail term (Lemma~\ref{lem:ellbound}). Below, $d=d_q$, $\tilde d=d_{\tilde q}$, $\eps=d-\tilde d$ and $\delta=\sup_{|k|\le K}|\eps(k)|$.

\begin{lemma}[analyticity of the data]\label{lem:anal}
For $q\in\Q$, $d$ is analytic in the open upper half-plane and continuous in the closed upper half-plane, and there are $\Theta_q,\theta_q>0$ such that $|d|\le\Theta_q$ and $\Rea d\ge\theta_q$ in the closed upper half-plane.
\end{lemma}
\begin{proof}
See Appendix~\ref{app:uniform}, \cite[Theorems~4.1(b) and~4.2]{CR92} and \cite[Theorems~4.14(b), 4.17]{Chen92} at $x=0$. The domain $\{(x,k):x\in\R,\ \Ima k\ge0\}$ used there contains the real axis.
\end{proof}

The ratio of the data difference to the data sum is bounded in the upper half-plane by its values on the real axis.

\begin{lemma}\label{lem:gbound}
For $q,\tilde q\in\Q$ let $\gamma=(d-\tilde d)/(d+\tilde d)$. Then for $K\ge1$,
\[
\sup_{\Ima k\ge0}|\gamma(k)|\le\bar\gamma:=\frac{\delta+2c_3K^{1-s}}{2b} .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:anal}, $|d+\tilde d|\ge\theta_q+\theta_{\tilde q}>0$ in the closed upper half-plane, so $\gamma$ is analytic in the open upper half-plane, continuous and bounded in the closed one: $|\gamma|\le(\Theta_q+\Theta_{\tilde q})/(\theta_q+\theta_{\tilde q})$. On the real axis, $|\gamma|\le|\eps|/(2b)$ by Proposition~\ref{prop:chen}(a). For $|k|\le K$ we have $|\eps|\le\delta$. For $|k|>K$, Proposition~\ref{prop:chen}(d) at $x=0$, where $p_-(0,k)=1$, gives $|d-1|\le c_3|k|^{1-s}$, and similarly for $\tilde d$, so $|\eps|\le2c_3K^{1-s}$. Thus $|\gamma|\le\bar\gamma$ on the real axis. Since $\gamma$ is bounded and analytic in the upper half-plane and continuous up to the boundary, the Phragm\'en--Lindel\"of principle gives $\sup_{\Ima k>0}|\gamma|\le\sup_\R|\gamma|\le\bar\gamma$.
\end{proof}

Integrating $\gamma(k)/k$ over a half-annulus bounds the scalar $\ell$.

\begin{lemma}\label{lem:ellbound}
For $q,\tilde q\in\Q$ and $K\ge k_\Q$, $|\ell(\eps)|\le4\bar\gamma$, where $\ell$ is defined by \eqref{eq:ell} with $P(0,k)=d(k)+\tilde d(k)$.
\end{lemma}
\begin{proof}
The initial values of the truncated impedances at $x=0$ are the data, so $P(0,k)=d+\tilde d$ and $\ell(\eps)=\frac{2}{\pi i}\int_{1\le|k|\le K}\gamma(k)k^{-1}\dd k$. The function $\gamma(k)/k$ is analytic in the interior of the half-annulus $\{1\le|k|\le K,\ \Ima k\ge0\}$ and continuous on its closure, so its integral over the boundary vanishes. Each of the two semicircular arcs contributes at most $\pi\bar\gamma$, hence $|\int_{1\le|k|\le K}\gamma/k\,\dd k|\le2\pi\bar\gamma$.
\end{proof}

In particular, a perturbation with $|\ell|\ge c\delta\log K$, such as a smoothed version of $\eps_\star$, is excluded for physical data by Lemma~\ref{lem:ellbound} whenever $c\delta\log K>4\bar\gamma$. Combining Proposition~\ref{prop:decomp} with Lemma~\ref{lem:ellbound} we obtain the following estimate for admissible pairs.

\begin{proposition}[$L^p$ stability with a tail term]\label{prop:Lp}
There is $C$, independent of $p$ and $K$, such that for $q,\tilde q\in\Q$, $K\ge k_\Q$, $\delta=\sup_{|k|\le K}|d_q-d_{\tilde q}|$ and $2\le p<\infty$,
\[
\|q_K-\tilde q_K\|_{L^p(0,1)}\le C\bigl(p\,\delta+K^{1-s}\bigr),\qquad \|q-\tilde q\|_{L^p(0,1)}\le C\bigl(p\,\delta+K^{2-s}\bigr).
\]
In particular, $\|q-\tilde q\|_{L^p(0,1)}\le C\,p\sup_{k\in\R}|d_q-d_{\tilde q}|$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:decomp} for two media and Lemma~\ref{lem:ellbound}, $\|E\|_{L^p}\le\|E-\ell(\eps)\|_{L^p}+|\ell(\eps)|\le C(p\delta+K^{1-s})$. The first inequality follows from \eqref{eq:EL2}, the second from Proposition~\ref{prop:obs} together with $K^{1-s}\le K^{2-s}$, and letting $K\to\infty$ gives the last statement.
\end{proof}

\subsection{Logarithmic spikes}\label{sec:sharp}
The factor $p$ in Proposition~\ref{prop:Lp} is necessary up to a scale determined by the tolerance, as the following admissible pairs show. Assume that $\Q$ satisfies the interior condition \eqref{eq:interior}. The pair is obtained by adding a smoothed logarithmic spike to $q_1$. Fix $x_*\in(0,1)$, $0<r_*<\min(x_*,1-x_*)$ and $\chi\in C_c^\infty(0,1)$ with $0\le\chi\le1$ and $\chi=1$ on $[x_*-r_*,x_*+r_*]$. For $0<w\le\frac12$ and $\delta'>0$ let
\[
h_w(x)=\delta'\chi(x)L_w(x-x_*),\qquad L_w(y)=\tfrac12\log(y^2+w^2),\qquad q=q_1,\quad\tilde q=q_1+h_w .
\]

\begin{proposition}[lower bound in $L^p$]\label{prop:Linf}
Assume that $\Q$ satisfies the interior condition. There are $c,\bar\delta>0$, depending on $\Q$, $q_1$, $c_0$, $x_*$, $r_*$ and $\chi$, such that for every $\delta\in(0,\bar\delta)$ there are $q,\tilde q\in\Q$ of the above form with
\[
\sup_{k\in\R}|d_q(k)-d_{\tilde q}(k)|\le\delta,\qquad\|q-\tilde q\|_{L^p(0,1)}\ge c\,\delta\min\Bigl(p,\log\frac1\delta\Bigr)\quad\text{for all }2\le p\le\infty .
\]
\end{proposition}

The proof relies on two lemmas, the first of which collects the size of the spike.

\begin{lemma}\label{lem:hsize}
There are $C_\chi,c_\chi,w_\chi>0$ depending only on $\chi$, $r_*$ and $s$ such that $\|h_w\|_{L^1}\le C_\chi\delta'$, $\|h_w\|_{L^\infty}\le\delta'(\log\frac1w+C_\chi)$, $|h_w(x_*)|=\delta'\log\frac1w$, $\|h_w\|_{C^s}\le C_\chi\delta'w^{-s}$, and, for $w\le w_\chi$ and $2\le p\le\infty$,
\[
\|h_w\|_{L^p}\ge c_\chi\,\delta'\min\Bigl(p,\log\frac1w\Bigr).
\]
\end{lemma}
\begin{proof}
For $|y|\le1$ we have $|L_w(y)|\le|\log|y||+1$, which gives the $L^1$ bound, and $\log w\le L_w(y)\le\frac12\log\frac54$, which gives the $L^\infty$ bound. Moreover $L_w(0)=\log w$. For $j\ge1$, $L_w^{(j)}(y)$ is $(-1)^{j-1}(j-1)!$ times the real part of $(y+iw)^{-j}$, so $|L_w^{(j)}|\le(j-1)!\,w^{-j}$, and the $C^s$ bound follows from the Leibniz formula and $\log\frac1w\le w^{-s}$.

For the lower bound, note that for $w\le|y|\le r_*<\frac1{\sqrt2}$ we have $L_w(y)\le\log(\sqrt2|y|)<0$, so $|h_w(x_*+y)|\ge\delta'\log\frac1{\sqrt2|y|}$. Substituting $t=\log\frac1{\sqrt2|y|}$ on both sides of $x_*$, we get
\[
\|h_w\|_{L^p}^p\ge\sqrt2\,\delta'^p\int_{t_*}^{t_w}t^pe^{-t}\dd t,\qquad t_*=\log\frac1{\sqrt2r_*},\quad t_w=\log\frac1{\sqrt2w}.
\]
If $t_*\le p\le t_w-1$, the integral is at least $\int_p^{p+1}t^pe^{-t}\dd t\ge p^pe^{-p-1}$, so $\|h_w\|_{L^p}\ge e^{-3/2}\delta'p$. Choose $w_\chi\le r_*/2$ so that $t_w-1\ge\max(2,t_*,\frac12\log\frac1w)$ for $w\le w_\chi$. If $p>t_w-1$, then $\|h_w\|_{L^p}\ge\|h_w\|_{L^{t_w-1}}\ge e^{-3/2}\delta'(t_w-1)$ by H\"older's inequality on $(0,1)$. If $p<t_*$, then $\|h_w\|_{L^p}\ge\|h_w\|_{L^2}\ge\delta't_*\sqrt{r_*}$, since $|h_w|\ge\delta't_*$ on $\{w\le|x-x_*|\le r_*\}$. The claim follows.
\end{proof}

The second shows that the data difference stays bounded as $w\to0$.

\begin{lemma}[uniform bound for the data difference]\label{lem:datah}
There is $C_*$ depending only on $\Q$ and $\chi$ such that for the above spike pair satisfying $q,\tilde q\in\Q$ and all real $k$, $|d_{\tilde q}(k)-d_q(k)|\le C_*\delta'$, independently of $w$.
\end{lemma}
\begin{proof}
Let $p^{\rm e}_+,\tilde p^{\rm e}_+$ be the exact impedances, $\varrho=\tilde p^{\rm e}_+-p^{\rm e}_+$, $\Pi=p^{\rm e}_++\tilde p^{\rm e}_+$ and $\Phi(t)=\exp(ik\int_0^t\Pi)$. Subtracting the two Riccati equations \eqref{eq:riccati} gives $\varrho'+ik\Pi\varrho=ikh_w$, $\varrho(1)=0$, hence $(\varrho\Phi)'=ikh_w\Phi$ and
\[
d_{\tilde q}-d_q=\varrho(0)=-ik\int_0^1h_w\,\Phi\dd t .
\]
Proposition~\ref{prop:chen}, applied to $q$ and $\tilde q$, gives $|\Phi|\le c_1$, $2b\le\Rea \Pi\le|\Pi|\le2B$ and $|\Pi'|\le2c_2$. For $|k|\le1$ this gives $|\varrho(0)|\le c_1\|h_w\|_{L^1}\le C\delta'$. For $|k|\ge1$ we integrate by parts, using $\Phi'=ik\Pi\Phi$ and $h_w(0)=h_w(1)=0$, and obtain
\[
\varrho(0)=\int_0^1\Bigl(\frac{h_w'}{\Pi}-\frac{h_w\Pi'}{\Pi^2}\Bigr)\Phi\dd t .
\]
The second term is at most $C\|h_w\|_{L^1}\le C\delta'$. In $h_w'=\delta'(\chi'L_w+\chi L_w')$, the part with $\chi'L_w$ is at most $C\delta'\|\chi'L_w\|_{L^1}\le C\delta'$. What remains is $\delta'I$ with
\[
I=\int\kappa(y)\,G(x_*+y)\dd y,\qquad\kappa(y)=L_w'(y)=\frac{y}{y^2+w^2},\qquad G=\frac{\chi\Phi}{\Pi}.
\]
The kernel $\kappa$ is odd, $|\kappa(y)|\le1/|y|$ and $|\kappa'(y)|\le1/y^2$, while $|G|\le C$ and $|G'|\le C|k|$. We extend $G$ by zero outside $(0,1)$. On $|y|\le1/|k|$ the oddness of $\kappa$ gives
\[
\Bigl|\int_{|y|\le1/|k|}\kappa(y)G(x_*+y)\dd y\Bigr|=\Bigl|\int_0^{1/|k|}\kappa(y)\bigl[G(x_*+y)-G(x_*-y)\bigr]\dd y\Bigr|\le\int_0^{1/|k|}\frac1y\cdot2Cy|k|\dd y=2C .
\]
On $y>1/|k|$, and similarly on $y<-1/|k|$, we write $\Phi=\Phi'/(ik\Pi)$ and integrate by parts once more:
\[
\int_{y>1/|k|}\frac{\kappa\chi}{\Pi}\Phi=-\Bigl.\frac{\kappa\chi\Phi}{ik\Pi^2}\Bigr|_{y=1/|k|}-\frac1{ik}\int_{y>1/|k|}\Bigl(\frac{\kappa\chi}{\Pi^2}\Bigr)'\Phi .
\]
Since $\chi=0$ at the other end, the boundary term is at most $|k|\cdot C/|k|=C$ in absolute value. We have $(\kappa\chi/\Pi^2)'=\kappa'\chi/\Pi^2+\kappa\chi'/\Pi^2-2\kappa\chi \Pi'/\Pi^3$. Since $\int_{y>1/|k|}|\kappa'|\le|k|$, $\chi'$ vanishes for $|y|\le r_*$, and $\int_{1/|k|<y<1}|\kappa|\le\log|k|$, the integral term is at most $\frac{C}{|k|}(|k|+1+\log|k|)\le C$. Hence $|I|\le C$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:Linf}]
We may take $C_*\ge1$ in Lemma~\ref{lem:datah}, and we set $\delta'=\delta/C_*$ and $w=(2C_\chi\delta'/M)^{1/s}$. For sufficiently small $\delta'$, the choice of $w$ ensures that $w\le\min(\frac12,w_\chi)$, $\|\tilde q-q_0\|_{C^s}\le M$, $\|h_w\|_\infty\le c_0$ and $h_w\in C_c^\infty(0,1)$. Hence $\tilde q\in\Q$. Moreover, $\log\frac1w\ge\frac1{2s}\log\frac1{\delta'}$, and Lemma~\ref{lem:hsize} gives
\[
\|q-\tilde q\|_{L^p}=\|h_w\|_{L^p}\ge\frac{c_\chi}{2s}\,\delta'\min\Bigl(p,\log\frac1{\delta'}\Bigr),\qquad 2\le p\le\infty .
\]
By Lemma~\ref{lem:datah}, $\sup_k|d_q-d_{\tilde q}|\le\delta$, and by the last display, $\|q-\tilde q\|_{L^p}\ge c\,\delta\min(p,\log\frac1\delta)$ for $\delta$ small enough.
\end{proof}

Propositions~\ref{prop:stab}, \ref{prop:Lp} and~\ref{prop:Linf} give matching bounds for tolerances above the truncation error.

\begin{corollary}[matching upper and lower bounds]\label{cor:sharp}
Assume that $\Q$ satisfies the interior condition. There are $\Theta\ge1$ and $\bar\delta,c,C>0$, with the same dependence as in Proposition~\ref{prop:Linf}, such that for $K\ge k_\Q$, $\Theta K^{2-s}\le\delta\le\bar\delta$ and $2\le p\le\infty$,
\[
c\,\delta\min\Bigl(p,\log\frac1\delta\Bigr)\le\sup\Bigl\{\|q_K-\tilde q_K\|_{L^p}:\ q,\tilde q\in\Q,\ \sup_{|k|\le K}|d_q-d_{\tilde q}|\le\delta\Bigr\}\le C\,\delta\min\Bigl(p,\log\frac1\delta\Bigr).
\]
In particular, the factor $\log K$ in Proposition~\ref{prop:stab} cannot be removed in the range $\delta\asymp K^{2-s}$, and the order of Corollary~\ref{cor:global} in $\eps_0$ is optimal.
\end{corollary}
\begin{proof}
\emph{Lower bound.} For $q,\tilde q$ of Proposition~\ref{prop:Linf}, Proposition~\ref{prop:obs} gives $\|q_K-\tilde q_K\|_{L^p}\ge c\delta\min(p,\log\frac1\delta)-2c_4K^{2-s}$, and $2c_4K^{2-s}\le\frac{2c_4}{\Theta}\delta\le\frac c2\delta\min(p,\log\frac1\delta)$ if $\Theta$ is large, since $\min(p,\log\frac1\delta)\ge2$ for $\delta\le e^{-2}$.  

\emph{Upper bound.} By Proposition~\ref{prop:Lp} and $K^{1-s}\le\delta$, the supremum is at most $C(p+1)\delta$. For the $L^\infty$ bound, let $K'=\delta^{-1/(m-1)}\le K$, which is $\ge k_\Q$ if $\bar\delta$ is small. By Proposition~\ref{prop:obs}, $\|q_K-\tilde q_K\|_\infty\le\|q_{K'}-\tilde q_{K'}\|_\infty+4c_4K'^{2-s}$, and it remains to use Proposition~\ref{prop:stab} and $N_{K'}(\eps)\le\delta(1+\frac1{s-2}\log\frac1\delta)$. Since $\|\cdot\|_{L^p}\le\|\cdot\|_{L^\infty}$, the supremum is at most $\min\bigl(C(p+1)\delta,\,C\delta\log\frac1\delta\bigr)\le\frac32C\,\delta\min(p,\log\frac1\delta)$, since $p\ge2$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:small}}\label{sec:small}
The proof of Theorem~\ref{thm:small}, given at the end of this subsection, needs three further lemmas. The first one depends on the vanishing of the medium at the measurement boundary.

\begin{lemma}\label{lem:intermediate}
There is $C$ depending only on $\Q$ such that the following holds. Let $q,\tilde q\in\Q$ have data $d,\tilde d$, let $K\ge\max(2,k_\Q)$, and let $\delta>0$ satisfy $\sup_{|k|\le K}|d(k)-\tilde d(k)|\le\delta$. Let $\gamma=(d-\tilde d)/(d+\tilde d)$, and let $\ell=\ell(d-\tilde d)$ be defined by \eqref{eq:ell} with $P(0,k)=d(k)+\tilde d(k)$. Then, with $L$ and $D$ as in Section~\ref{sec:prelim},
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item $|\gamma(z)|\le C|z|\,(\Ima z)^{-s-1}$ for $\Ima z>0$;
\item $|\ell|\le C\delta D$;
\item if $\delta\le K^{-s}$, then $|\ell|\le\dfrac2\pi\,\delta\log\min(K,L)+C\delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Write $y=\Ima z>0$. By Lemma~\ref{lem:anal} and the real-axis bounds, $|d|\le B$ and $\Rea d\ge b$ uniformly in the upper half-plane. Apply the bounded analytic maximum principle to $d$ and $\exp(-d)$, respectively. Normalize the right outgoing solution $u$ at $u(0)=1$ and put $v=u'/(iz)$. For $\mathcal F=\Rea(v\bar u)$ the equation gives
\[
 \mathcal F'=-y\big((1+q)|u|^2+|v|^2\big),\qquad
 \mathcal F(1)=|u(1)|^2,\qquad \mathcal F(0)=\Rea d.
\]
In particular the normalization is possible, since an unnormalized nonzero outgoing solution with $u(0)=0$ would contradict this identity. Thus $\int_0^1|u|^2\le B/(n_0 y)$. Integrating the derivative of $(v-u)e^{izt}$ from $0$ to $1$ and using $v(1)=u(1)$ gives
\[
 d(z)-1=-iz\int_0^1 q(t)u(t)e^{izt}\dd t .
\]
Since $|q(t)|\le Ct^s$, the Cauchy--Schwarz inequality bounds the right side by
\[
 C|z|y^{-1/2}\Bigl(\int_0^\infty t^{2s}e^{-2yt}\dd t\Bigr)^{1/2}=C|z|y^{-s-1}.
\]
The same bound for $\tilde d-1$ and $|d+\tilde d|\ge2b$ give (i).

(ii) On the upper half-disk of radius $K$ consider
$G(z)=(1-z^2/K^2)^{s+1}\gamma(z)$. On the diameter $|G|\le|\gamma|\le\delta/(2b)$ by Proposition~\ref{prop:chen}(a). On the semicircle $|1-z^2/K^2|=2y/K$, hence $|G|\le CK^{-s}$ by (i). The harmonic measure of the arc is
\[
 \omega(z)=\frac{2}{\pi}\arg\frac{K+z}{K-z}\le C|z|/K\quad (|z|\le K/2),
\]
as the fractional linear map sends the half-disk to the first quadrant. Since $\log^+(K^{-s}/\delta)=L-1$, the two-constants theorem gives
$|G(z)|\le C\delta\exp(\omega(z)(L-1))$.
Let $R=K/(2L)\le K/2$. For $|z|\le R$, $\Ima z\ge0$, we have $\omega(z)(L-1)\le C$ and $|1-z^2/K^2|\ge3/4$, so $|\gamma(z)|\le C\delta$. If $R>1$, the integral of $\gamma(z)/z$ over the boundary of the half-annulus $\{1\le|z|\le R,\ \Ima z\ge0\}$ vanishes as in the proof of Lemma~\ref{lem:ellbound}, and each of the two arcs contributes at most $\pi C\delta$. Hence, with $R_1=\max(1,R)$ and the first term absent if $R\le1$,
\begin{equation}\label{eq:ellsplit}
 |\ell|=\Bigl|\frac{2}{\pi i}\int_{1\le|k|\le K}\gamma(k)\frac{\dd k}{k}\Bigr|
 \le 4C\delta+\frac4\pi\int_{R_1}^K|\gamma(k)|\frac{\dd k}{k},\qquad \frac{K}{R_1}=\min(K,2L).
\end{equation}
Since $|\gamma|\le\delta/(2b)$ on the band and $\log\min(K,2L)\le D-1+\log2$, this proves (ii).

(iii) By Proposition~\ref{prop:chen}(d) at $x=0$, where $p_-=1$, we have $|d(k)-1|+|\tilde d(k)-1|\le2c_3k^{1-s}$ for $k\ge1$. Hence $|d+\tilde d|\ge2-2c_3k^{1-s}$, and together with $|d+\tilde d|\ge2b$ this gives $|\gamma(k)|\le\delta(\frac12+Ck^{1-s})$ for $1\le k\le K$. Inserting this bound in \eqref{eq:ellsplit} and using $\log\min(K,2L)\le\log\min(K,L)+\log2$ proves (iii).
\end{proof}

The second lemma serves the lower bound, which is obtained by perturbing the medium near the entrance. For a real function $h$, write $\mathcal H(k)=\int h(t)e^{2ikt}\dd t$. As \eqref{eq:ellformula} below shows, the scalar boundary term involves the integral of $\Rea(k\mathcal H(k))$ against $\dd k/k$. We need $k\mathcal H(k)$ to approximate a sine sum $\sum_{j\le N}\sin(j\theta)/j$, $\theta\propto k$, which contains both signs of the frequency, whereas the support constraint allows only positive spatial positions. The next lemma resolves this difficulty on the measured band. Part (i) is used in the proof of Theorem~\ref{thm:small}, while in part (ii) the sine sum carries Fej\'er weights, which give the sharp constant needed in the proof of Theorem~\ref{thm:lead}.

\begin{lemma}\label{lem:onesided}
There are constants $\theta_1,c>0$ and $A,C>0$, depending only on $s$, such that for every $K\ge2$ and every integer $N$ with $2\le N\le K$ the following hold.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item There is a real $h\in C_c^\infty(0,\theta_1N/K)$ satisfying
\begin{align*}
 \|h\|_{C^s}&\le K^s e^{AN},& \|h\|_1&\le K^{-1} e^{AN},&
 |\mathcal H(0)|&\le C N/K,\\
 \sup_{|k|\le K}|k\mathcal H(k)|&\le C,&&&
 \int_1^K\Rea(k\mathcal H(k))\frac{\dd k}{k}&\ge c\log N-C .
\end{align*}
\item There is a real $h\in C_c^\infty(0,\theta_1N/K)$ satisfying $\|h\|_{C^s}\le K^se^{AN}$, $\|h\|_1\le K^{-1}e^{AN}$, $0<\mathcal H(0)\le CN/K$ and
\begin{align}
 |k\mathcal H(k)|&\le 1+Ce^{-cN}\quad (|k|\le K),\label{eq:unitbound}\\
 |k\mathcal H(k)|&\le C N|k|/K\quad (|k|\le K),\label{eq:smallfreq}\\
 \Bigl|\int_1^K\Rea(k\mathcal H(k))\frac{\dd k}{k}-\log N\Bigr|&\le C.\label{eq:logN}
\end{align}
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Fix $\theta_0=1/16$, $\sigma_0=\theta_0/(2K)$, $\theta=2k\sigma_0$, $z=e^{i\theta}$, and set $S_N(\theta)=\sum_{j=1}^N\sin(j\theta)/j$. For $0<\theta\le \theta_0$,
\[
 |S_N(\theta)|\le C\min(N\theta,1),\qquad
 S_N(\theta)=(\pi-\theta)/2+O((N\theta)^{-1}).
\]
Indeed, the infinite sum follows by taking imaginary parts of $-\log(1-r e^{i\theta})$ as $r\uparrow1$, summation by parts gives the tail estimate, and for $N\theta\le1$ we use the direct bound $N\theta$. Thus on $[0,\theta_0]$ the sum is bounded below by a positive constant for $\theta\ge C_\sharp/N$ with $C_\sharp$ sufficiently large, while the integral of $|S_N|/\theta$ below $C_\sharp/N$ is bounded uniformly.

Replace $z^{-j}$ by the polynomial
\[
 P_j(z)=\sum_{r=0}^{2N}(-1)^r \binom{j+r-1}{r}(z-1)^r,
 \qquad Q(z)=\sum_{j=1}^N\frac{z^j-P_j(z)}{j}.
\]
Since $|z-1|\le|\theta|\le1/16$, the discarded tail is at most
$2^N(2|\theta|)^{2N+1}/(1-2|\theta|)$ by the binomial bound, and consequently
$Q(e^{i\theta})/(2i)=S_N(\theta)+O(|\theta|)$ uniformly, including at zero. The sum of absolute monomial coefficients of $Q$ is at most $e^{CN}$ by the same binomial bound and the coefficient sum $2^r$ for $(z-1)^r$. Also $Q(1)=0$ and $Q'(1)=2N$.

We write $Q(z)=\sum_l c_l(z^l-1)$ with $1\le l\le2N$. For $h_0=\sum_l c_l\mathbf1_{[0,l\sigma_0]}$ one has $k\mathcal H_0(k)=Q(z)/(2i)$ and $\mathcal H_0(0)=2N\sigma_0$. We convolve $h_0$ with $\sigma_0^{-1}\varphi(t/\sigma_0)$, where $\varphi\in C_c^\infty(0,1)$ is nonnegative of integral one. The resulting function $h$ has support compactly contained in $(0,(2N+1)\sigma_0)$, so we may take $\theta_1=2\theta_0$. Writing $S=\sum_l |c_l|\le e^{CN}$, we have $\|h\|_1\le 2N\sigma_0 S$ and $\|h^{(r)}\|_\infty\le S \sigma_0^{-r}\|\varphi^{(r)}\|_1$ for $0\le r\le s$, which give the stated bounds after increasing $A$. Convolution preserves the integral, and its multiplier differs from one by at most $|\theta|$, hence $k\mathcal H(k)=S_N(\theta)+O(|\theta|)$, with an error that integrates to $O(1)$ against $\dd k/k$. Integrating the lower bound for $S_N$ from $C_\sharp/N$ to $\theta_0$ and using $\theta_0/K\le C_\sharp/N$ proves the claim, with the constant enlarged for bounded $N$.

(ii) We keep $\theta_0$, $\sigma_0$, $\theta$, $z$, $P_j$ and $\varphi$ from (i) and replace the sine sum by
\[
 F_N(\theta)=\sum_{j=1}^N\omega_j\frac{\sin(j\theta)}{j},\qquad \omega_j=\frac2\pi\left(1-\frac{j}{N+1}\right).
\]
This is the convolution of the $2\pi$-periodic function $\Psi$ equal to $1-\theta/\pi$ on $(0,2\pi)$ with the Fej\'er kernel $\Phi_N$ of integral one, since the sine coefficients of $\Psi$ are $2/(\pi j)$. The kernel $\Phi_N(u)=|\sum_{j=0}^N e^{iju}|^2/(2\pi(N+1))$ is nonnegative and even, and $|\Psi|\le1$, so $|F_N|\le1$. Since $\sum_{j=1}^N\omega_j=N/\pi$, we also have $|F_N(\theta)|\le N|\theta|/\pi$. For $0<\theta<\pi$,
\begin{equation}\label{eq:FNasymp}
 \Bigl|F_N(\theta)-1+\frac\theta\pi\Bigr|\le\frac{\pi}{(N+1)\theta}.
\end{equation}
Indeed, for $|u|<\pi$ we have $\Psi(\theta-u)-\Psi(\theta)=u/\pi-2\cdot\mathbf 1_{\{u>\theta\}}$. The term $u/\pi$ integrates to zero against the even kernel, and $\Phi_N(u)\le\pi/(2(N+1)u^2)$ for $0<|u|\le\pi$, because $|\sin(u/2)|\ge|u|/\pi$. Hence $|F_N(\theta)-\Psi(\theta)|=2\int_\theta^\pi\Phi_N(u)\dd u\le\pi/((N+1)\theta)$.

Let now $Q(z)=\sum_{j=1}^N\omega_j(z^j-P_j(z))/j$. For $|k|\le K$ we have $|z-1|\le|\theta|\le \theta_0$, and the tail bound of (i) gives $|z^{-j}-P_j(z)|\le2^N(2|\theta|)^{2N+1}/(1-2|\theta|)\le3|\theta|\,32^{-N}$ for $1\le j\le N$. Since $\sum_{j=1}^N\omega_j/j\le1+\log N$,
\begin{equation}\label{eq:QFN}
 \frac{Q(e^{i\theta})}{2i}=F_N(\theta)+\rho_N(\theta),\qquad|\rho_N(\theta)|\le2(1+\log N)\,32^{-N}|\theta|\le Ce^{-cN}|\theta|\qquad(|\theta|\le \theta_0).
\end{equation}
As in (i), $Q$ has real coefficients, $Q(1)=0$, and the sum of the absolute values of its monomial coefficients is at most $e^{CN}$, because $\omega_j\le1$. Moreover $P_j'(1)=-j$, so $Q'(1)=2\sum_{j=1}^N\omega_j=2N/\pi$. Write $Q(z)=\sum_{l=1}^{2N}c_l(z^l-1)$, put $h_0=\sum_lc_l\mathbf 1_{[0,l\sigma_0]}$ and let $h$ be the convolution of $h_0$ with $\sigma_0^{-1}\varphi(t/\sigma_0)$. The support of $h$ and the bounds for $\|h\|_{C^s}$ and $\|h\|_1$ are obtained as in (i), and
\[
 k\mathcal H_0(k)=\frac{Q(z)}{2i},\qquad \mathcal H(0)=\mathcal H_0(0)=Q'(1)\sigma_0=\frac{\theta_0N}{\pi K}.
\]
The mollifier contributes the factor $\hat\varphi(\theta)=\int_0^1\varphi(u)e^{i\theta u}\dd u$, which satisfies $|\hat\varphi(\theta)|\le1$ and $|\hat\varphi(\theta)-1|\le|\theta|$. By \eqref{eq:QFN},
\[
 k\mathcal H(k)=\bigl(F_N(\theta)+\rho_N(\theta)\bigr)\hat\varphi(\theta),\qquad\theta=\frac{\theta_0k}{K},\quad|k|\le K .
\]
The bound \eqref{eq:unitbound} follows from $|F_N|\le1$, $|\hat\varphi|\le1$ and the bound for $\rho_N$, and \eqref{eq:smallfreq} from $|F_N(\theta)|\le N|\theta|/\pi$ and the bound for $\rho_N$. Since $F_N$ is real, $\Rea(k\mathcal H(k))=F_N(\theta)+O(|\theta|)$ for $|k|\le K$, with a constant independent of $N$ and $K$, and therefore
\[
 \int_1^K\Rea(k\mathcal H(k))\frac{\dd k}{k}=\int_{\theta_0/K}^{\theta_0}F_N(\theta)\frac{\dd\theta}{\theta}+O(1).
\]
If $N<1/\theta_0$, the integral on the right is at most $N\theta_0/\pi$ in modulus, and \eqref{eq:logN} holds because $\log N$ is bounded. If $N\ge1/\theta_0$, then $\theta_0/K\le1/N\le \theta_0$. The range $\theta_0/K\le\theta\le1/N$ contributes at most $1/\pi$ in modulus, by $|F_N(\theta)|\le N\theta/\pi$. On $[1/N,\theta_0]$ we use \eqref{eq:FNasymp}: the main term gives $\int_{1/N}^{\theta_0}\dd\theta/\theta=\log N+\log \theta_0$, and the two errors $\theta/\pi$ and $\pi/((N+1)\theta)$ integrate against $\dd\theta/\theta$ to at most $\theta_0/\pi$ and $\pi$, respectively. This proves \eqref{eq:logN}.
\end{proof}

The third lemma gives the first-order change of the data under a perturbation of the medium, with a remainder that is uniform over the class.

\begin{lemma}[derivative of the forward map]\label{lem:forward}
There is $C$ depending only on $\Q$ such that the following holds. Let $q\in\Q$ have exact impedances $p_\pm$, and let $h$ be real with $q+h\in\Q$. Denote the exact impedances of $q+h$ by $\tilde p_\pm$. Then for all $x\in[0,1]$ and real $k$,
\begin{equation}\label{eq:pLip}
 |\tilde p_\pm(x,k)-p_\pm(x,k)|\le c_1|k|\,\|h\|_{L^1(0,1)},
\end{equation}
and
\begin{equation}\label{eq:forward}
\begin{aligned}
 d_{q+h}(k)-d_q(k)&=\partial d_q[h](k)+r(k),\qquad |r(k)|\le C|k|^3\|h\|_{L^1(0,1)}^2 ,\\
 \partial d_q[h](k)&=-ik\int_0^1h(x)\exp\Bigl(2ik\int_0^xp_+(v,k)\dd v\Bigr)\dd x .
\end{aligned}
\end{equation}
Moreover, if $q=0$ on $[0,r_0]$ and $h$ is supported in $[0,r_0]$, then with $\alpha_\pm=(1\pm d_q)/2$,
\begin{equation}\label{eq:Ventrance}
 \partial d_q[h](k)=-ik\big(\alpha_+^2\mathcal H(k)+2\alpha_+\alpha_-\mathcal H(0)+\alpha_-^2\mathcal H(-k)\big).
\end{equation}
\end{lemma}
\begin{proof}
Let $\varrho=\tilde p_+-p_+$ and $\Pi=p_++\tilde p_+$. As in the proof of Lemma~\ref{lem:datah}, $\varrho'+ik\Pi\varrho=ikh$ and $\varrho(1)=0$, so
\[
 \varrho(x)=-ik\int_x^1h(t)\exp\Bigl(ik\int_x^t\Pi\Bigr)\dd t .
\]
The exponential is at most $c_1$ in modulus by Proposition~\ref{prop:chen}(b), which gives \eqref{eq:pLip} for the plus sign. The difference of the left impedances satisfies the analogous equation with initial value zero at $x=0$, and the same bound follows. Let $\sigma$ solve the linearized equation $\sigma'+2ikp_+\sigma=ikh$, $\sigma(1)=0$. Then $(\sigma e^{2ik\int_0^xp_+})'=ikh\,e^{2ik\int_0^xp_+}$, so $\sigma(0)=\partial d_q[h](k)$. The difference $\omega=\varrho-\sigma$ satisfies $\omega'+2ikp_+\omega=-ik\varrho^2$ and $\omega(1)=0$, hence
\[
 r(k)=\omega(0)=ik\int_0^1\varrho(x)^2\exp\Bigl(2ik\int_0^xp_+\Bigr)\dd x,\qquad |r(k)|\le c_1^3|k|^3\|h\|_1^2 .
\]

On $[0,r_0]$ the right outgoing solution normalized by $u(0)=1$ is $\alpha_+e^{ikx}+\alpha_-e^{-ikx}$, since $u'(0)/(ik)=d_q$. Since $ikp_+=u'/u$, the exponential in \eqref{eq:forward} equals $u(x)^2$ there, and expanding the square gives \eqref{eq:Ventrance}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small}]
We prove the upper bound and then two lower bounds: one from the spikes of Section~\ref{sec:sharp}, and the bound $W_2\ge c\delta D$ from the one-sided construction.

\emph{Step 1: upper bound.} Let $q,\tilde q\in\Q$ be a pair in the supremum, with $\hat q=q_K-\tilde q_K$ and data term $E$. By \eqref{eq:EL2}, Proposition~\ref{prop:decomp} and Lemma~\ref{lem:intermediate}(ii), for finite $p$,
\[
 \|\hat q\|_p\le C\|E\|_p\le C\big(\|E-\ell\|_p+|\ell|\big)\le C\delta(p+D).
\]
Hence $W_p\le C\delta(p+D)$. Proposition~\ref{prop:stab} gives $W_\infty\le C\delta(1+\log K)$. When $\delta\ge K^{-1}$ we may also apply the upper-bound argument of Corollary~\ref{cor:sharp} with the smaller band $\delta^{-1/(m-1)}$. Thus $W_\infty\le C\delta H$ for sufficiently small $\delta$ and large $K$. Since $W_p\le W_\infty$, this proves the upper bound of \eqref{eq:allscales}.

\emph{Step 2: a lower bound from the spikes.} For $\delta\ge K^{-1}$ the result $W_p\ge c\delta\min(p,H)$ follows directly from Corollary~\ref{cor:sharp}. For $\delta<K^{-1}$ we take the spike pair used there at tolerance $\delta_0=K^{-1}$ and connect its two media by $q_1+u h_w$, $0\le u\le1$, a segment that belongs to $\Q$ by convexity. Between any two parameters $u,v$ the data distance on the whole axis is at most $C\delta_0|u-v|$, because the proof of Lemma~\ref{lem:datah} uses only uniform bounds on the two media and the shape of their difference, now $(u-v)h_w$. We divide the segment into $\lceil C\delta_0/\delta\rceil$ equal pieces with $C\ge1$, so that each piece has data distance at most $\delta$. By the triangle inequality for the observable parts, for each fixed $p$ at least one piece, possibly depending on $p$, has $L^p$ distance at least $c\delta\min(p,\log K)$. This proves the claimed lower bound and supplies $W_2\ge c\delta$ throughout.

\emph{Step 3: the lower bound $W_2\ge c\delta D$.} Choose a fixed strictly admissible background $q_b$ that is flat on an entrance interval $[0,r_0]$, $r_0>0$. Such a background is obtained by multiplying $q_1$ from \eqref{eq:interior} by a cutoff vanishing on $[0,r]$ and equal to one on $[2r,1]$, whose derivatives of order $j$ are $O(r^{-j})$. Since on $[0,2r]$ we have $q_1^{(j)}=o(r^{s-j})$ for $0\le j\le s$ by the zero endpoint jets, the cutoff error tends to zero in $C^s$.

Set $N=\lfloor\lambda\min(K,L)\rfloor$ with fixed $\lambda>0$ so small that $\theta_1\lambda<r_0$, $2A\lambda\le1/2$, and $\lambda<1$. We only need the case $\min(K,L)$ sufficiently large, since otherwise Step~2 suffices. Let $h$ be the function of Lemma~\ref{lem:onesided}(i), which is supported in $(0,r_0)$. Write $d_b$ for the background data and $d_{\varsigma}$ for those of $q_b+\varsigma h$, where $\varsigma=\alpha_0\delta$ with a small fixed $0<\alpha_0\le1$. Since $L>1$,
\[
 \varsigma\|h\|_{C^s}\le\alpha_0 e^{1-L+AN},\qquad
 \varsigma e^{2AN}\le\alpha_0 K^{-s}e^{1-L/2}.
\]
In particular the perturbed medium belongs to $\Q$. By Lemma~\ref{lem:forward} applied to $\varsigma h$, for real $|k|\le K$,
\begin{equation}\label{eq:dtdb}
 d_{\varsigma}-d_b=\varsigma V(k)+r_{\varsigma}(k),\qquad
 V=\partial d_{q_b}[h],\qquad
 |r_{\varsigma}(k)|\le C |k|^3 \varsigma^2\|h\|_1^2\le C \varsigma^2 K e^{2AN}\le C\varsigma K^{1-s},
\end{equation}
and $V$ is given by \eqref{eq:Ventrance} with $\alpha_\pm=(1\pm d_b)/2$.
The middle term of \eqref{eq:Ventrance} requires control of $\mathcal H(0)$ despite the large coefficient norm. By Lemma~\ref{lem:onesided}(i) it is $O(N/K)$ before multiplication by the wave factors. Since $\alpha_-=O(k^{1-s})$ for $k\ge1$ by Proposition~\ref{prop:chen}(d) and $\alpha_+=1-\alpha_-$, we get
\[
 \sup_{|k|\le K}|V(k)|\le C,\qquad V(k)=-ik\mathcal H(k)+O(k^{2-s})\quad(1\le k\le K).
\]
Taking $\alpha_0$ sufficiently small therefore ensures $\sup_{|k|\le K}|d_{\varsigma}-d_b|\le\delta$. Also $(d_{\varsigma}+d_b)^{-1}=1/2+O(k^{1-s})$ for $k\ge1$ by the uniform real-axis bounds. For $\eps=d_{\varsigma}-d_b$, pairing $k$ with $-k$ in \eqref{eq:ell} gives
\begin{equation}\label{eq:ellformula}
 \ell(\eps)=\frac4\pi\int_1^K\Ima\frac{d_{\varsigma}-d_b}{d_{\varsigma}+d_b}\frac{\dd k}{k}
 =-\frac{2\varsigma}{\pi}\int_1^K\Rea(k\mathcal H(k))\frac{\dd k}{k}+O(\varsigma),
\end{equation}
since $K^{1-s}\log K$ is bounded. In particular $|\ell|\ge c\varsigma\log N-C\varsigma$.

Finally, \eqref{eq:rep}, Lemma~\ref{lem:kernel} and the uniform positive lower bound for $1+q_K$ give $\|E\|_2\le C\|\hat q\|_2$ by bounding the double integral by $C\|\hat q\|_1$. Proposition~\ref{prop:decomp} gives $\|E-\ell\|_2\le C\delta$. Therefore
\[
 W_2(K,\delta)\ge c\delta\log N-C\delta .
\]
For sufficiently large $\min(K,L)$ this yields the required lower bound. Combining it with Step~2 via $W_p\ge W_2$ and $\max(u,v)\ge(u+v)/2$ completes the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:lead}}\label{sec:leading}
The scalar response determines the leading coefficient when the amplification diverges. Throughout this subsection $\Q$ satisfies the interior condition. We first compare the kernels of Lemma~\ref{lem:rep} with exact kernels, then solve the Volterra equations and derive the scalar response, and we prove Theorem~\ref{thm:lead} at the end of the subsection. Write $\mathcal K_{K;q,\tilde q}$ for the kernel $\mathcal K$ of Lemma~\ref{lem:rep} and set
\[
 B_{K;q,\tilde q}(x,t)=\frac{2i}{\pi}\int_t^x\mathcal K_{K;q,\tilde q}(u,t)\dd u
 \quad (0\le t\le x\le1),
\]
so that the last term in \eqref{eq:rep} equals $\int_0^xB_{K;q,\tilde q}(x,t)\hat q(t)\dd t$. For the exact impedances $p^{\rm e}_\pm,\tilde p^{\rm e}_\pm$ of $q,\tilde q$ let $A^{\rm e}_\pm$ be defined as $A_\pm$ in Section~\ref{sec:upper}, with the exact impedances in place of the truncated ones, and set
\begin{equation}\label{eq:Bexact}
\begin{aligned}
 \mathcal K^{\rm e}_{q,\tilde q}(u,t)&=\lim_{k_*\to\infty}\int_{-k_*}^{k_*}k\bigl(e^{-A^{\rm e}_+(t,u;k)}+e^{A^{\rm e}_-(t,u;k)}\bigr)\dd k,\\
 B^{\rm e}_{q,\tilde q}(x,t)&=\frac{2i}{\pi}\int_t^x\mathcal K^{\rm e}_{q,\tilde q}(u,t)\dd u .
\end{aligned}
\end{equation}
Thus $B_q=B^{\rm e}_{q,q}$ and $\mathcal K_q=\mathcal K^{\rm e}_{q,q}$ are the kernels of \eqref{eq:Bq}.

\begin{lemma}[exact and truncated kernels]\label{lem:kernels}
There is $C$ depending only on $\Q$ such that for all $q,\tilde q,q',\tilde q'\in\Q$ the following hold.
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
\item The limit in \eqref{eq:Bexact} exists uniformly in $t,u\in[0,1]$. For $k_*\ge1$ the contribution of $|k|\ge k_*$ to the symmetric integral is at most $Ck_*^{4-s}$ in modulus. The kernel $B^{\rm e}_{q,\tilde q}$ is real and $|B^{\rm e}_{q,\tilde q}|\le C$.
\item If $\rho=\|q-q'\|_\infty+\|\tilde q-\tilde q'\|_\infty\le1$, then $\|B^{\rm e}_{q,\tilde q}-B^{\rm e}_{q',\tilde q'}\|_\infty\le C\rho^{(m-3)/(m+1)}$.
\item For $K\ge k_\Q$, $\|B_{K;q,\tilde q}-B^{\rm e}_{q,\tilde q}\|_\infty\le C K^{4-s}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $f=e^{-A^{\rm e}_+(t,u;k)}+e^{A^{\rm e}_-(t,u;k)}$. As in the proof of Lemma~\ref{lem:kernel}, $|f|\le2c_1$, the symmetric integral over $|k|\le k_*$ equals $2i\int_0^{k_*}k\,\Ima f\dd k$, and for $k\ge1$ we have $e^{A^{\rm e}_-}=\overline{e^{-A^{\rm e}_+}}\,e^z$ with $|z|\le2c_3k^{2-s}$ by Proposition~\ref{prop:chen}(d), and no truncation error occurs. Hence $|k\,\Ima f|\le Ck^{3-s}$ for $k\ge1$. Since $s\ge5$, this majorant is integrable and its integral over $k\ge k_*$ is at most $Ck_*^{4-s}$. The factor $2i/\pi$ makes $B^{\rm e}_{q,\tilde q}$ real.

(ii) By \eqref{eq:pLip}, at each real $k$ the exact impedances of $q$ and $q'$ differ by at most $c_1|k|\,\|q-q'\|_\infty$, and likewise for $\tilde q,\tilde q'$. The phases $A^{\rm e}_\pm$ therefore change by at most $c_1k^2\rho$. For complex numbers, $|e^{\alpha}-e^{\beta}|\le|\alpha-\beta|\max(|e^\alpha|,|e^\beta|)$, because $|e^{(1-\theta)\alpha+\theta\beta}|=|e^\alpha|^{1-\theta}|e^\beta|^\theta$ for $0\le\theta\le1$. Hence the integrand in \eqref{eq:Bexact} changes by at most $C|k|^3\rho$. Integrating over $|k|\le k_*$ and using (i) for both kernels on $|k|\ge k_*$, we obtain
\[
 \|B^{\rm e}_{q,\tilde q}-B^{\rm e}_{q',\tilde q'}\|_\infty\le C(k_*^4 \rho+k_*^{4-s})\qquad(k_*\ge1),
\]
and $k_*=\rho^{-1/(m+1)}$ gives the claim.

(iii) By Fubini's theorem we may integrate in $u$ first. In comparing each exponential on the band, write its difference as $e^{A(u)}(e^{\Delta(u)}-1)$, where $A$ is the signed exact phase from $t$ to $u$ and $\Delta$ is the signed difference between truncated and exact phases. By Proposition~\ref{prop:obs},
$|\Delta|+|\Delta'|\le CkK^{2-s}$ for $0<k\le K$, with derivatives in $u$. For $1\le k\le K$, $|A'|\ge2bk$ and $|A''|\le Ck$ by Proposition~\ref{prop:chen}(a), (b). With $F=e^\Delta-1$ we have $|F|+|F'|\le CkK^{2-s}$ because $kK^{2-s}\le1$. Thus both $F/A'$ and $(F/A')'$ are $O(K^{2-s})$. Integration by parts using $e^A=(e^A)'/A'$ gives
\[
 \left|\int_t^x e^{A(u)}(e^{\Delta(u)}-1)\dd u\right|\le C K^{2-s}.
\]
For $0<k<1$ the integrand is at most $CkK^{2-s}$. Multiplication by $k$ and integration up to $K$ give $CK^{4-s}$, and the part of $B^{\rm e}_{q,\tilde q}$ from $|k|\ge K$ is at most $CK^{4-s}$ by (i). Integrating in space first is important when $s=5$.
\end{proof}

\begin{lemma}[Volterra equations]\label{lem:volterra}
Let $\mu\in L^\infty(0,1)$ be real with $\mu\ge \mu_*>0$, let $B$ be a bounded measurable kernel on $\{0\le t\le x\le1\}$ with $|B|\le B_*$, and write $\mathcal Bf(x)=\int_0^xB(x,t)f(t)\dd t$. For $1\le p\le\infty$ and $g\in L^p(0,1)$ the equation
\[
 \mu f=g+\mathcal Bf
\]
has a unique solution $f\in L^p(0,1)$, and $\|f\|_p\le C\|g\|_p$ with $C$ depending only on $\mu_*$ and $B_*$. If $f_1,f_2$ are the solutions for two sets of data $(\mu_i,B_i,g_i)$ satisfying the same bounds, then
\[
 \|f_1-f_2\|_p\le C\Bigl(\|g_1-g_2\|_p+\bigl(\|\mu_1-\mu_2\|_\infty+\|B_1-B_2\|_\infty\bigr)\|g_2\|_p\Bigr).
\]
\end{lemma}
\begin{proof}
The $j$-th power of the Volterra operator $f\mapsto \mu^{-1}\mathcal Bf$ has norm at most $(B_*/\mu_*)^j/j!$ on $L^p$, so successive approximation gives existence and uniqueness. The bound follows as for \eqref{eq:EL2}: with $Y(x)=\int_0^x|f|$ we have $Y'\le \mu_*^{-1}|g|+(B_*/\mu_*)Y$. For the last assertion, subtract the two equations,
\[
 (\mu_1-\mathcal B_1)(f_1-f_2)=g_1-g_2+\bigl[(\mu_2-\mu_1)+(\mathcal B_1-\mathcal B_2)\bigr]f_2 ,
\]
and apply the bound to both sides.
\end{proof}

By Lemmas~\ref{lem:kernels}(i) and~\ref{lem:volterra}, the function $U_q$ of \eqref{eq:coefficient} is well defined. It is real and not identically zero, and $\|U_q\|_\infty\le C$ uniformly in $q\in\Q$. In particular $0<\A_p<\infty$. By Lemma~\ref{lem:kernels}(ii) and the last assertion of Lemma~\ref{lem:volterra},
\begin{equation}\label{eq:Ucont}
 \|U_q-U_{q'}\|_\infty\le C\|q-q'\|_\infty^{(m-3)/(m+1)}\qquad(q,q'\in\Q,\ \|q-q'\|_\infty\le1).
\end{equation}
\begin{lemma}[scalar response]\label{lem:scalar}
There is $C$ depending only on $\Q$ such that the following holds. Let $K\ge\max(2,k_\Q)$ and $0<\delta\le K^{-s}$, and let $q,\tilde q\in\Q$ satisfy $\|d_q-d_{\tilde q}\|_{L^\infty(0,K)}\le\delta$. Let $\hat q=q_K-\tilde q_K$, and let $\ell=\ell(d_q-d_{\tilde q})$ be defined by \eqref{eq:ell} with $P(0,k)=d_q+d_{\tilde q}$. Then for $2\le p<\infty$,
\begin{equation}\label{eq:scalarresponse}
 \|\hat q-\ell U_q\|_p\le C\bigl(p\,\delta+K^{-\kappa}|\ell|\bigr),\qquad \kappa=\frac{(m-1)(m-3)}{m+1}.
\end{equation}
\end{lemma}
\begin{proof}
Write the log ratio in \eqref{eq:rep} as $\mu_K\hat q$, where
\[
 \mu_K(x)=\int_0^1\frac{\dd v}{1+\tilde q_K(x)+v\hat q(x)} ,
\]
and let $\mathcal B_K,\mathcal B_q$ be the triangular integral operators with kernels $B_{K;q,\tilde q},B_q$. With $\mu_q=(1+q)^{-1}$, \eqref{eq:rep} and \eqref{eq:coefficient} read $(\mu_K-\mathcal B_K)\hat q=E$ and $(\mu_q-\mathcal B_q)U_q=1$. Hence
\[
 (\mu_K-\mathcal B_K)(\hat q-\ell U_q)
 = E-\ell+\ell\big[(\mu_q-\mu_K)+(\mathcal B_K-\mathcal B_q)\big]U_q .
\]
Corollary~\ref{cor:bias} and $\delta\le K^{-s}$ give $\|q-\tilde q\|_\infty\le C(\delta(1+\log K)+K^{2-s})\le CK^{2-s}$. Together with Proposition~\ref{prop:obs} this shows that $1+q_K$ and $1+\tilde q_K$ differ from $1+q$ by at most $CK^{2-s}$, so $\|\mu_K-\mu_q\|_\infty\le CK^{2-s}$. By Lemma~\ref{lem:kernels}(ii), (iii),
\[
 \|B_{K;q,\tilde q}-B_q\|_\infty\le C\bigl(K^{4-s}+K^{-(m-1)(m-3)/(m+1)}\bigr)\le CK^{-\kappa}.
\]
The coefficient $\mu_K$ is bounded below and $B_{K;q,\tilde q}$ is bounded, uniformly in the pair. Lemma~\ref{lem:volterra}, the bound $\|E-\ell\|_p\le Cp\delta$ of Proposition~\ref{prop:decomp} and $\|U_q\|_\infty\le C$ give \eqref{eq:scalarresponse}.
\end{proof}

\begin{lemma}[upper bound with the leading constant]\label{lem:upper}
There is $C$ depending only on $\Q$ such that for $K\ge\max(2,k_\Q)$, $0<\delta\le K^{-s}$ and $2\le p<\infty$,
\begin{equation}\label{eq:upper}
 \frac{W_p(K,\delta)}{\delta}\le\A_p\log\min(K,L)+C\,p,\qquad L=1+\log\frac1{\delta K^s}.
\end{equation}
\end{lemma}
\begin{proof}
For a pair in the supremum, Lemma~\ref{lem:scalar} gives $\|\hat q\|_p\le|\ell|\,\|U_q\|_p+C(p\delta+K^{-\kappa}|\ell|)$. Here $\frac2\pi\|U_q\|_p\le\A_p$, and $|\ell|\le\frac2\pi\delta\log\min(K,L)+C\delta$ by Lemma~\ref{lem:intermediate}(iii). Since $K^{-\kappa}\log K$ is bounded, \eqref{eq:upper} follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lead}]
The bounds $0<\A_p<\infty$ were noted before \eqref{eq:Ucont}.

\emph{Step 1: upper limit.} When $D\to\infty$, eventually $\delta\le K^{-s}$ and $D=1+\log\min(K,L)$. Lemma~\ref{lem:upper} then gives $W_p/(\delta D)\le\A_p+Cp/D$.

\emph{Step 2: attaining the coefficient.} Fix any strictly admissible $q_b$ that is flat on an entrance interval $[0,r_0]$, as in Step~3 of the proof of Theorem~\ref{thm:small}. As noted in Step~1, eventually $\delta\le K^{-s}$, so that $\delta K^s=e^{1-L}$. Put $M_1=\min(K,L)$ and $N=\lfloor M_1/\log M_1\rfloor$ for $M_1$ large. Then $N/K\to0$, $N/L\to0$ and $\log N=\log M_1-\log\log M_1+o(1)\sim D$. Let $h$ be the function of Lemma~\ref{lem:onesided}(ii) for this $N$, which is supported in $(0,r_0)$ as soon as $\theta_1N/K<r_0$. For $0<\varsigma\le\delta$ write $d_b$ for the data of $q_b$ and $d_{\varsigma}$ for those of $q_b+\varsigma h$. Since $N=o(L)$,
\[
 \varsigma\|h\|_{C^s}\le\delta K^se^{AN}=e^{1-L+AN}\longrightarrow0,
\]
so $q_b+\varsigma h\in\Q$ for large $M_1$, and Lemma~\ref{lem:forward} gives the decomposition $d_{\varsigma}-d_b=\varsigma V+r_{\varsigma}$ of \eqref{eq:dtdb}, where $V=\partial d_{q_b}[h]$ is given by \eqref{eq:Ventrance} with $\alpha_\pm=(1\pm d_b)/2$ and, for $|k|\le K$,
\begin{equation}\label{eq:rtbound}
 |r_{\varsigma}(k)|\le C|k|^3\varsigma^2\|h\|_1^2\le C\varsigma\,\delta Ke^{2AN}=C\varsigma\,K^{1-s}e^{1-L+2AN}.
\end{equation}

We next bound $V$ on the band. Since $|\alpha_\pm|\le(1+B)/2$, \eqref{eq:smallfreq} and $\mathcal H(0)\le CN/K$ give $|V(k)|\le CN|k|/K$ for $|k|\le K$. For $1\le k\le K$ we have $\alpha_-=O(k^{1-s})$ by Proposition~\ref{prop:chen}(d) and $\alpha_+=1-\alpha_-$, so \eqref{eq:unitbound} and $k\mathcal H(0)\le Ck$ give
\begin{equation}\label{eq:Vlarge}
 V(k)=-ik\mathcal H(k)+O(k^{2-s}),\qquad|V(k)|\le1+Ce^{-cN}+Ck^{2-s}\qquad(1\le k\le K),
\end{equation}
and the second bound holds for $-K\le k\le-1$ as well, because $V(-k)=\overline{V(k)}$. Take $k_*=(K/N)^{1/m}$, so that $1\le k_*\le K$. Using the first bound for $|k|\le k_*$ and \eqref{eq:Vlarge} for $k_*\le|k|\le K$, we obtain
\begin{equation}\label{eq:Vsup}
 \sup_{|k|\le K}|V(k)|\le1+C\bigl(e^{-cN}+(N/K)^{(m-1)/m}\bigr).
\end{equation}

Let $\vartheta$ be the sum of the last term in \eqref{eq:Vsup} and of $CK^{1-s}e^{1-L+2AN}$, with the constant of \eqref{eq:rtbound}. Then $\vartheta\to0$, since $N\to\infty$, $N/K\to0$ and $N=o(L)$. With $\varsigma=\delta/(1+\vartheta)$ we have $\sup_{|k|\le K}|d_{\varsigma}-d_b|\le \varsigma(1+\vartheta)=\delta$, and $\varsigma=(1-o(1))\delta$. The derivation of \eqref{eq:ellformula} uses the bound \eqref{eq:Vsup}, the first relation in \eqref{eq:Vlarge}, the bound $|r_{\varsigma}|\le C\varsigma K^{1-s}$ and $(d_{\varsigma}+d_b)^{-1}=1/2+O(k^{1-s})$ for $k\ge1$, so \eqref{eq:ellformula} holds for $\eps=d_{\varsigma}-d_b$. Together with \eqref{eq:logN} it gives
\[
 \ell(\eps)=-\frac{2\varsigma}{\pi}\bigl(\log N+O(1)\bigr),\qquad|\ell(\eps)|=\Bigl(\frac2\pi+o(1)\Bigr)\delta D .
\]
Apply Lemma~\ref{lem:scalar} to the pair $q=q_b$, $\tilde q=q_b+\varsigma h$, for which $\ell(d_q-d_{\tilde q})=-\ell(\eps)$. Since $K^{-\kappa}\to0$,
\[
 W_p(K,\delta)\ge\|\hat q\|_p\ge|\ell(\eps)|\,\|U_{q_b}\|_p-C\bigl(p\,\delta+K^{-\kappa}|\ell(\eps)|\bigr)=\Bigl(\frac2\pi\|U_{q_b}\|_p+o(1)\Bigr)\delta D .
\]
This gives a lower limit at least $(2/\pi)\|U_{q_b}\|_p$.

These backgrounds are dense in $\Q$ in the uniform norm. Indeed, given $q\in\Q$, a convex combination of $q$ with a small positive proportion of $q_1$ from \eqref{eq:interior} is strictly admissible and uniformly close to $q$, and multiplying it by the cutoff of Step~3 of the proof of Theorem~\ref{thm:small} changes it by $o(1)$ in $C^s$ as $r\to0$, by the same argument. By \eqref{eq:Ucont}, the supremum of $\|U_{q_b}\|_p$ over these backgrounds equals $\sup_{q\in\Q}\|U_q\|_p$, and the lower limit is at least $\A_p$.
\end{proof}

\section{Numerical examples}\label{sec:num}
The examples below illustrate the scalar mechanisms behind Theorems~\ref{thm:small} and~\ref{thm:lead}: the boundary term $\ell$ of Proposition~\ref{prop:decomp}, its realization in Proposition~\ref{prop:lower} and Remark~\ref{rem:obstruction}, and the cancellation behind the spikes of Proposition~\ref{prop:Linf}. The inputs in Figure~\ref{fig:stab} are data perturbations, not differences of the data of two admissible media, and $\delta=10^{-3}$ is much larger than $K^{-s}$ for the band edges tested. The worst-case modulus $W_p$ itself is not computed. The exponentially small tolerances at which the amplification becomes comparable to $\log K$ (Remark~\ref{rem:small}) are not resolved numerically.

The true medium is $q^\dagger=\varpi(x)\bigl(0.6\sin^2(3\pi x)+0.3\bigr)$, where $\varpi(x)=\exp\bigl(1-1/(1-(2x-1)^2)\bigr)$ on $(0,1)$ and $\varpi=0$ elsewhere. We write $\Delta q_K=\mathcal R_K(d_q+\eps)-\mathcal R_K(d_q)$ and take $\delta=10^{-3}$. The perturbations are finite, and the linearized predictions serve only for comparison. Phase-matched perturbations use $x_*=0.5$, and random-phase perturbations are $\eps(k_j)=\delta e^{2\pi i\theta_j}$ with independent $\theta_j$ uniform on $[0,1]$. For the spikes we take $x_*=0.5$, $\delta'=10^{-3}$, and for $\chi$ the function $\varpi$ rescaled to $[0.2,0.8]$ and extended by zero, so that $\chi(0.5)=1$. Since $\chi$ has no flat plateau, this is a variant of the construction in Section~\ref{sec:sharp}. We vary $w$ at fixed $\delta'$, so the family has no uniform $C^s$ bound as $w\to0$. For Figure~\ref{fig:stab} we use the fourth-order Runge--Kutta method with 2000 spatial steps, frequency spacing $0.025$, and trapezoidal quadrature from the first positive node, the first interval being approximated by its right endpoint. For Table~\ref{tab:spike} we take $\lfloor\max(4000,40K)\rfloor$ spatial steps, 50 equally spaced frequencies from $0.02$ to $1$ and 1500 logarithmically spaced frequencies from $1$ to $K$, counting $1$ once, with $K=\min(4/w,3000)$. The maximum is sampled, and the integrals use trapezoidal quadrature.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_stability_en.pdf}
\caption{Response to data perturbations, $\delta=10^{-3}$. (a) $\|\Delta q_K\|_{L^\infty}/\delta$; (b) $\|\Delta\log(1+q_K)\|_{L^2}/\delta$, the quantity on the left-hand side of \eqref{eq:rep}.}\label{fig:stab}
\end{figure}

\emph{General perturbations.} For the input $i\delta$ the linearized scalar term has leading order $\ell\approx(2/\pi)\delta\log K$. In the $L^2$ norm of the log ratio, the linearized analogue of Lemma~\ref{lem:scalar} (cf.\ \eqref{eq:replin} and Proposition~\ref{prop:decomp}) gives the predicted slope $(2/\pi)\|U_{q^\dagger}/(1+q^\dagger)\|_2\approx0.639$ against $\log K$, with $U_{q^\dagger}$ computed from \eqref{eq:coefficient}; the two-point slope of the $i\delta$ curve in Figure~\ref{fig:stab}(b) between $K=32$ and $K=128$ is $0.626$. For the $L^\infty$ response in Figure~\ref{fig:stab}(a) we use $(2/\pi)\|U_{q^\dagger}\|_\infty\approx1.680$ only as a heuristic benchmark, since the finite-$p$ estimate does not give a uniform approximation near the entrance; the corresponding two-point slope is $1.700$.

In the same heuristic sense, the leading term in Proposition~\ref{prop:decomp} suggests a slope of $(2/\pi)(1+q^\dagger(0.5))\approx1.21$ for the input $i\delta e^{2ikT_*}$ in Figure~\ref{fig:stab}(a), while in Figure~\ref{fig:stab}(b) this response varies little at the larger band edges. The response to $\delta e^{2ikT_*}$ levels off over the tested range, and restricting this input to $[K/2,K]$ also gives a bounded response, consistent with $\int_{K/2}^{K}\dd k/k=\log 2$. The random-phase response in Figure~\ref{fig:stab}(b) is about $0.05$: random phases cancel in $\ell$, in agreement with Proposition~\ref{prop:decomp} and Remark~\ref{rem:obstruction}.

\emph{Logarithmic spikes.} We use $\eps=d(q^\dagger)-d(q^\dagger+h_w)$, with the sign convention of Section~\ref{sec:sharp}. By Lemma~\ref{lem:datah} the data difference should stay of size $\delta'$ while $\|h_w\|_\infty$ grows like $\log(1/w)$, and by Lemma~\ref{lem:ellbound} the signed integral $\ell$ should stay bounded although the integral of $|\gamma|/k$ grows. Table~\ref{tab:spike} shows both effects: $\ell(\eps)$ changes little over the final three rows while the absolute integral continues to increase. This is the cancellation behind Proposition~\ref{prop:Linf}.

\begin{table}[t]
\centering
\caption{Logarithmic spikes, all quantities divided by $\delta'=10^{-3}$; $\gamma=\eps/(d_q+d_{\tilde q})$ as in Lemma~\ref{lem:gbound}.}\label{tab:spike}
\begin{tabular}{ccccc}
\toprule
$w$ & $\sup|\eps|$ & $\|h_w\|_{L^\infty}$ & $\ell(\eps)$ & $\frac4\pi\int_1^{K}|\gamma|/k\,\dd k$\\
\midrule
$10^{-1}$ & 2.14 & 2.30 & $0.32$ & 2.01\\
$3\cdot10^{-2}$ & 2.42 & 3.51 & $0.39$ & 2.58\\
$10^{-2}$ & 2.81 & 4.61 & $0.42$ & 2.97\\
$3\cdot10^{-3}$ & 2.98 & 5.81 & $0.43$ & 3.52\\
$10^{-3}$ & 3.03 & 6.91 & $0.43$ & 4.08\\
\bottomrule
\end{tabular}
\end{table}

\section{Concluding remarks}\label{sec:disc}
We have studied the stability of the truncated trace formula reconstruction for the one-dimensional multi-frequency inverse medium problem with impedance data. Under the interior condition, Theorem~\ref{thm:small} gives $W_p(K,\delta)/\delta\asymp D+\min\{p,H\}$ throughout its range of parameters. For each fixed $2\le p<\infty$, the ratio $W_p(K,\delta)/(\delta D)$ tends to $\A_p$ as $K$ and $D$ tend to infinity, and $\A_p$ is determined by the response $U_q$ to the scalar boundary term.

It remains open whether an analogous scalar obstruction occurs in higher dimensions, for instance for a fixed angular mode of a radial medium. Gopal, Hoskins and Rokhlin \cite{GHR} give a radial trace reconstruction in two dimensions. A sharp stability modulus for such a reconstruction would require accounting for the change in the impedance and the positivity argument at the origin.

\appendix
\section{Uniform estimates for the forward and truncated systems}\label{app:uniform}
We prove the forward and truncation estimates of Section~\ref{sec:prelim} under the stated smoothness and endpoint conditions, keeping the constants uniform over $\Q$.

\paragraph{Exact impedances.}
For the right outgoing solution write $u'=izv$, $v'=iz n^2u$ with $u(1)=v(1)=1$. The components are entire in $z$ by the convergent iterated integral series. For $\Ima z\ge0$,
\[
 (\Rea(v\bar u))'=-(\Ima z)(n^2|u|^2+|v|^2),
\]
so $\Rea(v\bar u)\ge1$ and $p_+=v/u$ is analytic up to the real axis locally, including zero. On each bounded half-disk Gronwall bounds $|u|+|v|$ uniformly, whence $|u|$ and $\Rea p_+$ have uniform positive lower bounds. Reversing the medium gives the same conclusions for $p_-$.

For large $|z|$ put $a_0=n$ and define
\[
 a_{j+1}=-\frac{a_j'+\sum_{l=1}^{j}a_l a_{j+1-l}}{2n}
 \quad(0\le j<s-1),\qquad \mathcal P=\sum_{j=0}^{s-1} a_j(iz)^{-j}.
\]
These real coefficients are uniformly bounded in $C^{s-j}$ and the coefficients of positive index vanish at both endpoints. Thus $\mathcal P(1)=1$ and $r=\mathcal P'+iz(\mathcal P^2-n^2)=O(|z|^{1-s})$. For $\Omega=p_+-\mathcal P$ we have $\Omega'+2iz\mathcal P\Omega=-r-iz\Omega^2$, $\Omega(1)=0$. The backward propagator $\exp(2iz\int_x^t \mathcal P)$ for $x\le t$ is uniformly bounded because $\mathcal P=n+O(|z|^{-1})$ and $\Ima z\ge0$. Hence $\mathcal M(x)=\sup_{x\le t\le1}|\Omega(t)|$ satisfies
$\mathcal M(x)\le C|z|^{1-s}+C|z|\mathcal M(x)^2$. Continuity starting at $\mathcal M(1)=0$ gives $\mathcal M(0)\le2C|z|^{1-s}$ for large $|z|$, since equality at the first crossing would contradict this inequality. Reflection gives the expansion for $p_-$ with $iz$ replaced by $-iz$, since each $a_j$ changes by $(-1)^j$ under reflection of its argument and medium. In particular $a_1=-q'/(4(1+q))$. For real $k$ the two polynomials are conjugate, $\Ima p_\pm=O(1/|k|)$, and $p_\pm'=O(1)$ by the Riccati equation. Together with the bounded-frequency estimates this proves Proposition~\ref{prop:chen} and Lemma~\ref{lem:anal}. On large upper semicircles $p_+-p_-=i q'/(2(1+q)z)+O(|z|^{-2})$. Closing the real interval by such a semicircle proves the symmetric trace formula of Section~\ref{sec:prelim}.

\paragraph{Integrated trace tail.}
Write $\Xi=p_+-\overline{p_-}$ for real $k$. Then $\Xi'=-ik(p_++\overline{p_-})\Xi$ and $|\Xi(0,k)|\le C k^{1-s}$ for $k\ge1$. Since the propagator is bounded, its phase derivative has modulus at least $2bk$ and its second derivative of phase is $O(k)$, one spatial integration by parts gives
$|\int_0^x \Xi(u,k)\dd u|\le Ck^{-s}$. Since $\Rea \Xi=\Rea(p_+-p_-)$, the omitted symmetric tail of the trace formula integrated from $0$ to $x$ is at most $C K^{1-s}$ uniformly. Here we pair $k$ with $-k$ before exchanging integrals. The paired integrand is bounded by $Ck^{1-s}$ before spatial integration.

\paragraph{Continuation of the truncated system.}
For fixed $K$ use $q_K'=(1+q_K)(\log(1+q_K))'$ with the right side specified by the trace integral. This is a locally Lipschitz polynomial ODE on the real space of pairs of continuous conjugate-symmetric functions and a real scalar. Local uniqueness preserves the symmetry and $1+q_K$ is positive as long as the solution exists. Set $v_\pm=p_{K,\pm}-p_\pm$ and $g=q_K-q$. On any initial interval on which
\[
 \max_{\pm}\sup_{|k|\le K}|v_\pm(x,k)|\le K^{-2},\qquad |g(x)|\le n_0/2
\]
we have $v_\pm'\pm2ikp_\pm v_\pm=\pm ik(g-v_\pm^2)$ and $v_\pm(0)=0$. Write $V(x)$ for the maximum of $|v_\pm|$ up to $x$ on the band. The exact propagators $\mathcal E_\pm(t,u)=\exp(\mp2ik\int_t^u p_\pm)$ give
\[
 V(x)\le C K\left(\int_0^x|g(t)|\dd t+V(x)^2\right).
\]
In the integrated difference of the trace formulas the term linear in $g$ has kernel proportional to
$\int_{-K}^K k(\mathcal E_++\mathcal E_-)\dd k$. This kernel is uniformly bounded using only exact impedances: for positive $k\ge1$, conjugate pairing gives an integrand bounded by $Ck^{3-s}$, since $\mathcal E_--\overline{\mathcal E_+}=O(k^{2-s})$ by Proposition~\ref{prop:chen}(d). For the terms with $v_\pm^2$, integrate first in $u$ from $t$ to $x$. The same integration by parts as for the tail gives $|k\int_t^x \mathcal E_\pm(t,u)\dd u|\le C$. Including the tail and comparing the log ratio with $g$ therefore yields
\[
 |g(x)|\le C K^{1-s}+C\int_0^x|g(t)|\dd t+C K V(x)^2.
\]
Since $V$ is nondecreasing, Gronwall on $[0,x]$ bounds $\sup_{u\le x}|g(u)|$ by $C(K^{1-s}+K V(x)^2)$. Substitution into the inequality for $V$ gives $V(x)\le C_1 K^{2-s}+C_1 K^2 V(x)^2$. Starting from zero the continuous function $V$ cannot first attain $2C_1K^{2-s}$ for large $K$, because $K^{4-s}\to0$. Thus $V\le2C_1K^{2-s}$ and $|g|\le C(K^{1-s}+K^{5-2s})\le C'K^{1-s}$. Both improve the assumed bounds strictly for large $K$. For fixed $K$ the polynomial vector field and its derivative are bounded on bounded balls, so the solution extends to $1$, proving Proposition~\ref{prop:obs}.

\section*{Acknowledgements}
\noindent\textit{Use of generative AI.} Generative AI tools were used in the preparation of this paper. The authors take full responsibility for its content.

\end{document}